%% file: flagship.tex
\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsfonts,amssymb,amsthm,booktabs,graphicx,microtype}
\usepackage[textwidth=460pt,top=0.94in,bottom=0.96in,footskip=26pt]{geometry}
\usepackage{enumitem,placeins,caption,xcolor}

\usepackage[hidelinks,pdftitle={Retrieval Capacity of Softmax Attention}]{hyperref}
\usepackage{bookmark}
\setlist{nosep,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Ball}{\mathbb B}
\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\Diag}{\operatorname{diag}}
\newcommand{\spmax}{\lambda_{\max}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\begin{document}
\begin{center}
{\LARGE\bfseries Retrieval Capacity of Softmax Attention\par}
\vspace{12pt}
{\large Kunal Tyagi\par}
\vspace{3pt}
{\normalsize\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}\par}
\end{center}
\begin{abstract}
We give an exact geometric characterization of how many records a softmax head can retrieve with a specified minimum probability. Independent unit-ball queries and keys and arbitrary positive record weights reduce to a Gaussian eigenvalue problem on their midpoints. In dimension 24 at score scale \(21.35888\), the Leech shell attains the exact 90\% capacity of 196,560 records and every design with one more record falls short. At large score scale and fixed dimension 1, 2, 8 or 24, Gaussian theta series give the exact leading address density and the information loss from a finite support budget. For centered values and all assignments, the fixed-dimensional reconstruction density depends on two Gaussian theta sums. We determine the largest identification margin compatible with that density. For 196,560 records we find the exact finite worst-case reconstruction optimum over all designs of prescribed value dispersion, classify every optimizer, and exclude larger banks at the same tolerance. Centered values require width 196,559 at equality. A controlled GPU check shows how finite precision can violate a probability floor even when every address is selected correctly.
\end{abstract}

\section{Introduction}
A softmax head can rank each intended record first and still put too little probability on it for accurate reconstruction. If a query gives its target probability \(\tau\) and the values have diameter \(D\), the output lies within \((1-\tau)D\) of the target value. We ask how many records can have such a probability guarantee at a given score scale. The keys and probes may be chosen independently, and the records may have unequal weights.

Theorem~\ref{thm:profile} converts joint feasibility into a symmetric Gaussian eigenvalue problem. One midpoint per record suffices and the optimal weights follow from a positive eigenvector. The reduction gives an exact 196,560-record example with a strict converse at the next cardinality, a high-dimensional threshold, and a fixed-dimensional density law (Theorems~\ref{thm:cap} and \ref{thm:planardensity}). Corollary~\ref{cor:finite-sibson} gives the exact leading sensitivity under a finite support budget and expresses the corresponding Gaussian-channel information loss as a dual theta series. A separate rational certificate strengthens the dimension-128 upper endpoint to 6,118 at the conventional score scale and a 90\% floor (Theorem~\ref{thm:sharper}).

The all-assignment problem fixes probes and keys before the values are bound to records. At the Leech cardinality, Theorem~\ref{thm:finite-leech-binding} determines the exact minimax reconstruction error over all ball geometries, positive masses, and unit value codes of prescribed dispersion. It also classifies the optimizers and rules out any larger cardinality at the same accuracy. Theorem~\ref{thm:bind} treats value width when the key dimension grows. Theorem~\ref{thm:binding-density} gives the exact reconstruction density in fixed key dimensions and the largest identification margin that preserves it. The controlled precision experiments measure the gap between selecting an address and preserving its probability under finite-precision scoring.

\input{capacity}
\input{universal}
\input{planar_density}
\input{bindings}

\input{finite-leech-binding}
\input{binding-density}
\input{flagship-diagnostics}

\section{Relation to earlier work}
Ramsauer et al.~\cite{ramsauer} linked continuous Hopfield updates to attention with exponential storage for well-separated patterns, and later work analyzed random patterns~\cite{lucibello,hu}; kernelized linear attention also uses structured addressing bases~\cite{kata}. Here the probability floor controls each addressed value's softmax weight, and the midpoint reduction transfers spherical energy optima to independent keys, probes, and positive weights.

The Gaussian-channel identity relates total sensitivity to order-\(1/2\) Sibson capacity~\cite{sibson,fan}. The uniform probability converse uses the smallest diagonal across all probes. Our all-assignment formulation follows work on permutation-independent Hebbian linear attention~\cite{linear,tyagi}. The geometry of the value codebook and the Gaussian energy play different roles in the value-width threshold. The spherical energy minima and Euclidean Gaussian auxiliary functions used here are established inputs~\cite{cohn,kerdockopt,openaiplanar,ckmrv}.

\section{Scope and open problems}
The finite results concern designed memories with bounded keys and probes and a fixed record bank visible to every query. At the conventional scale in dimension 128, the certified 90\% capacity interval is 5,910 to 6,118. Fixed-dimensional leading constants outside dimensions 1, 2, 8 and 24 remain open, as does how these bounds relate to learned key and query geometries.

\section*{AI use}
Generative AI tools (ChatGPT, Codex, and Gemini) assisted with drafting, theorem formulation, proof development, literature comparison, and numerical certificate implementation and checking. The author reviewed and takes full responsibility for all proofs, calculations, and claims in this manuscript.

{\raggedright

\input{flagship-references}
}
\clearpage
\appendix
\input{asymptotic}
\input{construction}
\input{mub}
\input{flagship-binding-details}

\input{finite-leech-binding-proof}
\input{binding-density-proof}
\end{document}

%% file: capacity.tex
\section{A probability profile for softmax memory}\label{sec:profiles}
Let $K\subset\mathbb R^d$ be compact, convex and nonempty. With $n$ keys $k_j\in K$, one query $x_i\in K$ for each desired record, scale $\rho>0$ and common column masses $w_j>0$, define
\begin{equation}\label{eq:prob}
 P_{ij}=\frac{w_j e^{\rho x_i^\top k_j}}{\sum_{\ell=1}^n w_\ell e^{\rho x_i^\top k_\ell}} .
\end{equation}
The physical input vectors for standard scaled dot-product attention are $\sqrt d\,x_i$ and $\sqrt d\,k_j$ when $\rho=\sqrt d$. The unit ball assumption on the rescaled vectors is a design constraint. We do not presume learned post-rotary keys satisfy it. We require every record to be visible to every probe. A target vector $\tau$ has positive entries, which need not agree.

\begin{theorem}[Simultaneous addressability]\label{thm:profile}
Write $D_\tau=\Diag(\sqrt{\tau_i})$ and $G_{ij}(z)=e^{-\rho\|z_i-z_j\|^2/2}$. Then
\begin{equation}\label{eq:profile}
 \max_{x,k\in K^n,\ w>0}\min_i \frac{P_{ii}}{\tau_i}
 =\left[\min_{z\in K^n}\spmax\!\left(D_\tau G(z)D_\tau\right)\right]^{-1}.
\end{equation}
In particular, a design meeting all targets exists exactly when the minimum on the right before inversion is at most one. One can always take $x_i=k_i=z_i$ for a suitable choice of masses.
\end{theorem}
\begin{proof}
Set $M_{ij}=P_{ij}/P_{ii}$ and $z_i=(x_i+k_i)/2\in K$. The masses cancel in the product of opposite entries. The identity $a^\top b=\|(a+b)/2\|^2-\|(a-b)/2\|^2$ gives
\[
 \sqrt{M_{ij}M_{ji}}
 =\exp[-\rho (x_i-x_j)^\top(k_i-k_j)/2]\ge G_{ij}(z).
\]
Pairing the terms $u_i^2 M_{ij}$ and $u_j^2 M_{ji}$ and taking their arithmetic mean shows that for every $u\ge0$,
\begin{equation}\label{eq:amgm}
 u^\top G(z)u\le\sum_{i,j}u_i^2M_{ij}=\sum_i u_i^2/P_{ii}.
\end{equation}
Take $u=D_\tau v$. An entrywise positive matrix has a positive top eigenvector, so the largest eigenvalue is at most $\max_i\tau_i/P_{ii}$.

Conversely, at any $z$ let $v>0$ be a top eigenvector with eigenvalue $\lambda$ for $D_\tau G D_\tau$. Put $a=D_\tau v$, $x_i=k_i=z_i$, and $w_i=a_i e^{-\rho\|z_i\|^2/2}$. Then $P_{ij}=a_jG_{ij}/(Ga)_i$ and every diagonal equals $\tau_i/\lambda$. Compactness gives a minimizing $z$.
\end{proof}

There are two useful consequences. First, starting with any untied design and taking $\tau_i=P_{ii}$, the midpoint construction and eigenvector rescaling weakly improve every diagonal simultaneously. Second, with fixed logits $L$ the best common diagonal over column masses is $1/\lambda_{\rm PF}(B)$ for $B_{ij}=\exp(L_{ij}-L_{ii})$. Indeed $P_{ii}=w_i/(Bw)_i$. Multiplying $Bw\le c w$ by a positive left eigenvector gives $c\ge\lambda_{\rm PF}(B)$, with equality at a right eigenvector. The latter is classical Perron balancing. The additional step in Theorem~\ref{thm:profile} is a geometric reduction in the original dimension. Equation~\eqref{eq:profile} still involves a potentially hard point-placement problem.

\subsection{From a sum of probabilities to a Gaussian channel}
Define $S_n$ as the largest possible sum of the $n$ diagonal probabilities, allowing the queries to be chosen separately. This is the maximum total sensitivity of a softmax dictionary. Let $E_n$ be the minimum of $\sum_{ij}p_ip_jG_{ij}(z)$ over $z\in K^n$ and probability vectors $p$ with zero coordinates allowed.
\begin{proposition}\label{prop:energy}
We have $S_n=1/E_n$. On the unit ball, $\log S_n$ equals the order-$1/2$ Sibson information capacity of a unit-noise Gaussian channel with peak input norm $2\sqrt{\rho}$ and at most $n$ input points.
\end{proposition}
\begin{proof}
For a given design put $s=\sum_i P_{ii}$, $p_i=P_{ii}/s$ in \eqref{eq:amgm}. This gives $E_n\le1/s$. At an energy minimizer, variations between positive masses imply $(Gp)_i=E_n$ on the support. Set $x_i=k_i=z_i$ and $w_i=p_i e^{-\rho\|z_i\|^2/2}$ there. Then $P_{ii}=p_i/E_n$. Splitting an atom with its probe into identical labeled copies leaves the sum unchanged, so exactly $n$ rows are allowed.

For channel inputs $a_i=2\sqrt\rho\,z_i$ with masses $p_i$ and conditional densities $\phi_i$ of $\mathcal N(a_i,I_d)$, the order-$1/2$ information is
\[
 -\log\int_{\mathbb R^d}\Big(\sum_i p_i\sqrt{\phi_i(y)}\Big)^2\,\dd y
 =-\log\sum_{ij}p_ip_j e^{-\|a_i-a_j\|^2/8}.
\]
Completing the square yields the equality. Maximizing proves the claim.
\end{proof}
This gives a direct translation from a peak-constrained channel to memory. Reciprocal energy for a symmetric similarity matrix is already a diversity identity \cite{diversity}. The Gaussian integral and support transitions also have precedents \cite{sibson,fan}. Here the midpoint argument includes independently chosen probes. The identity concerns a sum of optimal probabilities. A sum alone can conceal failures on particular keys.

\subsection{Finite and asymptotic limits}
Let $N(d,\rho,\tau)$ count the maximum number of records for which every diagonal is at least $\tau$ in the unit ball. Extra records whose diagonal is unconstrained can be deleted, increasing the other probabilities. For $U$ uniform on the unit sphere set
\[
 M_d(t)=\EE e^{tU_1},\qquad E_d(\rho)=e^{-\rho} M_d(\rho),\qquad R=\tau^{-1}-1.
\]
The meaning of $E_d(\rho)$ is the energy of the uniform sphere law. We distinguish it from the earlier $E_n$ over at most $n$ atoms by its explicit argument.

\begin{theorem}[Sharp probability threshold]\label{thm:cap}
For all $d\ge1$, $\rho>0$, $0<\tau<1$, equal masses and tied keys suffice to attain at least $\lfloor1+R/E_d(\rho)\rfloor$ records. For fixed $\tau$ as $d\to\infty$, $\rho\to\infty$ and $\rho=O(d)$, even with arbitrary masses and probes,
\begin{equation}\label{eq:limit}
 N(d,\rho,\tau)=(1+o(1))\frac{R}{E_d(\rho)} .
\end{equation}
In particular $N(d,\sqrt d,\tau)\sim R\exp(\sqrt d-1/2)$.
\end{theorem}
\begin{proof}[Proof of achievability]
Minimize the total off-diagonal Gaussian interaction over $n$ labeled sphere points. With all other points fixed, moving point $i$ to a uniform random sphere point cannot lower the cost in expectation. Its interaction is therefore at most $(n-1)E_d(\rho)$. Use the points as both keys and probes with equal masses. Then $P_{ii}\ge[1+(n-1)E_d(\rho)]^{-1}$ simultaneously. Appendix~\ref{app:limit} proves the converse.
\end{proof}
For heterogeneous targets put $b_i=\tau_i/(1-\tau_i)$, $B=\sum_i b_i$. Minimizing $\sum_{i\ne j} b_i b_jG_{ij}$ in the same way gives $\sum_{j\ne i} b_jG_{ij}\le(B-b_i)E_d(\rho)$. Hence $(B-\min b_i)E_d(\rho)\le1$ suffices with masses $b_i$. In the opposite direction, taking $u=b$ in \eqref{eq:amgm} gives
\begin{equation}\label{eq:odds}
 \sum_{i\ne j} b_i b_jG_{ij}\le B.
\end{equation}
These inequalities supply a way of budgeting different levels of attention across records.

For small dictionaries Jensen's inequality and $\sum_{ij}\|z_i-z_j\|^2\le2n^2$ yield a simpler result from \eqref{eq:amgm} with $u=\mathbf1$. For $n>1$ the optimal minimum diagonal is at most
\begin{equation}\label{eq:simplex}
 [1+(n-1)e^{-\rho n/(n-1)}]^{-1}.
\end{equation}
A regular simplex attains it if $n\le d+1$. This is related to simplex optimality in classification \cite{collapse}. For $d=128,\ \rho=\sqrt{128},\ \tau=0.999$, the optimum is exactly 93 records. The non-simplex regimes require stronger bounds.

%% file: universal.tex
\subsection{When can the entire optimization move to the sphere?}\label{sec:universal}

A spherical packing generally supplies a lower bound. A matching upper bound needs to cover arbitrary probes and every possible key in the interior. Two reductions give this step for different objectives. The second permits a larger score scale than the first.

\begin{lemma}[Boundary principle]\label{lem:boundary}
A positive finite sum $f(x)=\sum_j b_j e^{-a\|x-y_j\|^2/2}$ with $y_j$ in the closed unit ball has no interior minimum there if $0<a\le d$.
\end{lemma}
\begin{proof}
At an interior minimum normalize the summands to probabilities $p_j$. Vanishing gradient implies $\sum p_j y_j=x$. Consequently
\[
 \frac{\Delta f(x)}{af(x)}=a\sum_j p_j\|x-y_j\|^2-d
 =a\big(\textstyle\sum_j p_j\|y_j\|^2-\|x\|^2\big)-d\le0,
\]
which contradicts a positive semidefinite Hessian unless equality holds. Equality requires $a=d$, $x=0$ and all centers of norm one. For any sufficiently small $r>0$ and uniform unit vector $U$, the mean of $f(rU)/f(0)$ is $e^{-dr^2/2} M_d(dr)<1$. Indeed $\EE U_1^{2j}=(2j-1)!!/[d(d+2)\cdots(d+2j-2)]$ is strictly smaller than the corresponding Gaussian moment $(2j-1)!!/d^j$ for $j\ge2$, and odd moments vanish. This rules out a local minimum also in the equality case.
\end{proof}

\begin{theorem}[Two reductions to unit vectors]\label{thm:boundary}
Take $n\ge2$, $K$ the unit ball and any strictly positive target profile.
\begin{enumerate}[label=(\roman*)]
\item If $2\rho\le d$, every optimizer in \eqref{eq:profile} has $x_i=k_i$ of unit norm for every $i$.
\item If $\rho\le d$, every minimum of $\sum_{i\ne j}G_{ij}(z)$ over the ball has unit norms.
\end{enumerate}
\end{theorem}
\begin{proof}
For (i), fix all midpoint variables except one in a minimizing $D_\tau G D_\tau$ and write the matrix as
$\bigl(\begin{smallmatrix}\tau_i&v(x)^\top\\v(x)&B\end{smallmatrix}\bigr)$.
Its optimal largest eigenvalue $\lambda$ strictly exceeds that of $B$, by positivity. The Schur complement shows that the present coordinate minimizes $v(x)^\top(\lambda I-B)^{-1}v(x)$ with value $\lambda-\tau_i$. A smaller value would make the full matrix strictly smaller than $\lambda I$ in positive definite order. The inverse is entrywise nonnegative by the Neumann series. Products of two Gaussian entries in $v$ are positive constants times
$\exp[-\rho\|x-(z_j+z_k)/2\|^2]$. Apply Lemma~\ref{lem:boundary} with $a=2\rho$. For any optimal original design the midpoint inequality forces its midpoints to minimize the same spectral radius. A boundary midpoint of two unit-ball vectors requires them to coincide. For (ii) fix the other $n-1$ points and use $a=\rho$ directly.
\end{proof}

\begin{corollary}[Transfer of an energy optimum]\label{cor:universal}
Suppose $0<\rho\le d$. Let a spherical $n$-point configuration minimize Gaussian energy there and have constant off-diagonal row sum $R_n=\sum_{j\ne i}\exp[-\rho(1-k_i^\top k_j)]$. Write $p_n^*$ for the optimal minimum diagonal in the unit-ball problem, allowing untied probes and arbitrary masses. Then
\[
 p_n^*=\frac1{1+R_n},\qquad p_{n+1}^*\le\frac1{1+n R_n/(n-1)} .
\]
For every $\tau$ strictly above the second bound and at most the first value, $N(d,\rho,\tau)=n$.
\end{corollary}
\begin{proof}
In \eqref{eq:amgm} put $u=\mathbf1$. By part (ii), the off-diagonal sum at the midpoints is at least $nR_n$. Tied keys with uniform masses attain equality. For $n+1$ midpoints sum this lower bound over all deletions. Each ordered pair occurs $n-1$ times. The average off-diagonal row sum is therefore at least $nR_n/(n-1)$. Monotonicity under deletion proves the claim. At the $n$-point optimum, equality throughout forces every midpoint onto the sphere, hence $x_i=k_i$ for every $i$. Equality in each paired arithmetic mean with $u=\mathbf1$ then forces $w_i=w_j$ for all $i,j$. In particular, unit probes, tied keys and equal masses are necessary at these optima even when $2\rho>d$.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Exact unrestricted counts at chosen score scales. The scales are rational examples selected inside the transfer intervals. They are not the default $\sqrt d$ scale. Each probability bound is rounded outward.}\label{tab:univ}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Configuration & $d$ & $\rho$ & $\tau$ & $p_n^*$ at least & $p_{n+1}^*$ at most & Exact $N$\\
\midrule
$E_8$ & 8 & 7.356 & .40 & .4005285181 & .3995264065 & 240\\
Nine signed bases & 16 & 9.44 & .90 & .9000155086 & .8997020723 & 288\\
Nine signed bases & 16 & 12.614 & .99 & .9900157036 & .9899812638 & 288\\
Nine signed bases & 16 & 15.687 & .999 & .9990014406 & .9989979649 & 288\\
Leech & 24 & 21.35888 & .90 & .9000003275 & .8999998697 & 196,560\\
\bottomrule
\end{tabular*}
\end{table}

The classical universal optimality theorems of Cohn and Kumar \cite{cohn} and Cohn, de Laat and Leijenhorst \cite{kerdockopt} supply the energy optima in Table~\ref{tab:univ}. The potential is completely monotone in squared distance. Repeated points cause no exception, by continuity from distinct configurations. The 288-point result uses the dimension-16 code only. Optimal separation in higher dimensions is a different property. The contribution here is the transfer to softmax with unconstrained positive masses and independent unit-ball probes, including a strict exclusion at the next cardinality.

For reproducibility, each row has one antipode. The other inner products are balanced in sign. In $E_8$ there are 112 entries of absolute value $1/2$ and 126 zeros. The dimension-16 code has 256 of absolute value $1/4$ and 30 zeros. The Leech shell has 9,200 of absolute value $1/2$, 94,208 of absolute value $1/4$ and 93,150 zeros. The first and last counts follow by combining antipodality with the second and fourth spherical design moments $1/d$ and $3/[d(d+2)]$. The middle counts follow directly from the nine bases. Rational exponential bounds certify both inequalities. The scale matters. We verify the 90\% count throughout $21.358873\le\rho\le21.358882$ by checking the endpoints. The best probability is nondecreasing in $\rho$ because one can shorten a probe at higher scale. The proof does not extend the exact count to an arbitrary temperature. The Leech result involves all feasible designs in the stated domain. It is a statement about ideal probabilities at a chosen scale, not evidence that a trained head already implements lattice addressing.

%% file: planar_density.tex
\subsection{Fixed dimension at high score scale}\label{sec:planardensity}
The high-dimensional limit in Theorem~\ref{thm:cap} sends dimension and score scale to infinity together. At fixed dimension and large score scale, the ball rescaling leads to a Euclidean Gaussian comparison. For \(d=1,2,8,24\), let \(\Lambda_d\) be the covolume-one integer, triangular, \(E_8\), or Leech lattice, respectively, and set
\[
 \Theta_d(s)=\sum_{v\in\Lambda_d} \exp\!\left(-\frac{\|v\|^2}{2s^{2/d}}\right),\qquad s>0.
\]
This is the Gaussian row sum, including the diagonal, for the corresponding lattice of density \(s\).

\begin{theorem}[Fixed-dimensional address density]\label{thm:planardensity}
Fix \(d\in\{1,2,8,24\}\) and \(0<\tau<1\), and let \(s_\tau\) be the unique positive solution of \(\Theta_d(s_\tau)=\tau^{-1}\). If \(v_d\) is the volume of the \(d\)-dimensional unit ball, then
\[
 N(d,\rho,\tau)=v_d s_\tau\rho^{d/2}+O_{d,\tau}(\rho^{(d-1)/2})
 \qquad(\rho\to\infty).
\]
This includes arbitrary positive record weights and untied keys and queries.
\end{theorem}

The planar case uses OpenAI's sharp Gaussian minorant preprint~\cite{openaiplanar}. The scalar, eight-dimensional and twenty-four-dimensional cases use published results~\cite{cohn,ckmrv}.

\begin{proof}
The series for \(\Theta_d\) converges uniformly on each interval \((0,S]\) with \(S<\infty\), is strictly increasing and tends to \(1\) as \(s\) decreases to zero. It grows without bound as \(s\) increases, as seen by summing over any finite set of lattice vectors. These facts give the unique \(s=s_\tau\).

Write \(r=\sqrt{\rho}\), rescale the unit ball to \(B_r\), and put \(A=v_d r^d\) and \(k(x)=e^{-\|x\|^2/2}\). The points of \(s^{-1/d}\Lambda_d\) inside \(B_r\) have each Gaussian row sum at most \(\tau^{-1}\). The largest eigenvalue is at most the maximum row sum, so Theorem~\ref{thm:profile} makes this configuration feasible. Counting fundamental cells and their intersections with the boundary yields \(sA+O_{d,\tau}(r^{d-1})\) points.

For the converse, the spectral condition shows that a unit cube holding \(m\) points has \(me^{-d/2}\le \tau^{-1}\), by testing the vector constant on those points and zero elsewhere. Thus feasible cardinalities are bounded by \(O_{d,\tau}(r^d)\). Take a maximum configuration, for which the preceding construction gives \(n\ge c_{d,\tau}r^d\) at large \(r\). Apply Lemma~\ref{lem:gaussian-volume} with \(c=1\) to its midpoints and test the all-ones vector in Theorem~\ref{thm:profile}. This gives
\[
 \tau^{-1}\ge 1+\frac1n\sum_{i\ne j}e^{-\|x_i-x_j\|^2/2}
 \ge \Theta_d(s)+b_1\left(\frac nA-s\right)-O_{d,\tau}(r^{-1}).
\]
Since \(\Theta_d(s)=\tau^{-1}\) and \(b_1>0\), this proves the upper bound.
\end{proof}

This theorem concerns designed memories in the stated fixed dimensions. The sharp minorant controls the finite ball boundary, and the spectral reduction transfers the result to arbitrary keys, probes and weights in that ball.

\begin{lemma}[Finite-volume Gaussian comparison]\label{lem:gaussian-volume}
Let \(d\in\{1,2,8,24\}\) and fix a Gaussian exponent multiplier \(c>0\), a lattice density \(s>0\) and a unit-cube occupancy bound \(L\). For \(r\ge1\) and \(n\ge1\) labeled points \(x_1,\ldots,x_n\) in the closed ball \(B_r\) of volume \(A=v_dr^d\), define
\[
 A_c(s)=\sum_{v\in\Lambda_d\setminus\{0\}}\exp\left(-\frac{c\|v\|^2}{2s^{2/d}}\right).
\]
There is a constant \(b_c>0\), depending on \(c,s,d\), for which every such configuration with at most \(L\) points per unit cube satisfies
\[
 \frac1n\sum_{i\ne j}e^{-c\|x_i-x_j\|^2/2}
 \ge A_c(s)+b_c\left(\frac nA-s\right)
             -O_{c,s,d,L}(r^{d-1}/n).
\]
\end{lemma}

\begin{proof}
For \(d=2,8,24\), use the sharp Gaussian auxiliary functions from the triangular-lattice preprint~\cite[Theorem~1.2]{openaiplanar} for \(d=2\), whose stated Lean scope includes the all-exponent Gaussian minorants, and Cohn et al.~\cite[Section~1.3]{ckmrv} for \(d=8,24\). Apply their unit-density statements to \(e^{-c\|x\|^2/(2s^{2/d})}\) and compose the auxiliary with \(x\mapsto s^{1/d}x\). In these dimensions the result is a radial Schwartz function \(f\le e^{-c\|\cdot\|^2/2}\) with \(\widehat f\ge0\), equality at nonzero points of \(s^{-1/d}\Lambda_d\), and \(\widehat f=0\) at its nonzero dual points. Use \(\widehat f(\xi)=\int f(x)e^{-2\pi i x^\top \xi}\,dx\). Poisson summation gives \(A_c(s)=s b_c-f(0)\), where \(b_c=\widehat f(0)>0\) since \(f(0)=\int\widehat f\ge0\) and \(A_c(s)>0\).

For \(d=1\), use Cohn--Kumar~\cite[Proposition~9.6]{cohn} with the squared-distance potential \(F(u)=e^{-cu/(2s^2)}\) and rescale their \(h\) by \(f(x)=h(sx)\). Their identity gives \(A_c(s)=s b_c-f(0)\) directly. The Fourier transform is nonnegative, so \(f(0)\ge0\), and hence \(b_c>0\). For this Gaussian the auxiliary has finite absolute first moment, as needed below. In the interpolation formula of Proposition~9.6, the even function \(h\) has the origin cardinal coefficient \(h(0)=-2\sum_{k\ge1}[U(k)+kU'(k)]\), where \(U(t)=F(t^2)\). Pair the indices \(k,-k\). After factoring out \(\sin^2\pi x/\pi^2\), the paired coefficient of \(U(k)\) is \((x-k)^{-2}+(x+k)^{-2}-2/x^2\), and that of \(U'(k)\) is \((x-k)^{-1}-(x+k)^{-1}-2k/x^2\). For \(1\le k\le |x|/2\) these are \(O(k^2/|x|^4)\) and \(O(k^3/|x|^4)\), respectively. For larger \(k\), retain the sine factor to bound the pole terms uniformly and use Gaussian decay of \(U\) and \(U'\). This proves \(h(x)=O(|x|^{-4})\). In all four dimensions the integrable Fourier representation gives positivity on finite signed measures. Continuity extends the minorant inequality to the origin.

Let \(\mu=\sum_i\delta_{x_i}\), let \(\nu\) be Lebesgue measure restricted to \(B_r\), and write \(E_f(\eta,\zeta)=\iint f(x-y)\,d\eta(x)\,d\zeta(y)\). Fourier positivity gives \(E_f(\eta,\eta)\ge0\) for finite signed measures. The overlap volume of the ball and its translate by \(u\) differs from \(A\) by at most \(C_d r^{d-1}\|u\|\), so \(E_f(\nu,\nu)=A b_c+O(r^{d-1})\). Also \(E_f(\mu,\nu)=nb_c+O(r^{d-1})\): for each \(x_i\) the error is bounded by \(\int_{\|u\|\ge r-\|x_i\|}|f(u)|\,du\). Unit-width bands of boundary distance each contain \(O_{d,L}(r^{d-1})\) points by the occupancy bound, and their tail integrals are summable by the finite absolute first moment. The same occupancy bound gives \(n/A=O_{d,L}(1)\) for \(r\ge1\).

Apply positivity to \(\mu-(n/A)\nu\) to get \(E_f(\mu,\mu)\ge n^2 b_c/A-O(r^{d-1})\). Minorize the Gaussian on the ordered off-diagonal pairs, remove \(n f(0)\), and substitute the Poisson identity.
\end{proof}

\subsection{Sensitivity with a finite support budget}\label{sec:finite-sibson}
Fan et al.~\cite{fan} study the support of optimizers for scalar peak-constrained Sibson information. Here the support budget is prescribed. In the geometric setting above this gives an exact leading constant, even when the optimizing input masses are unequal.

\begin{corollary}[Sensitivity at fixed density]\label{cor:finite-sibson}
Let \(d\in\{1,2,8,24\}\), \(s>0\) be fixed, and \(n=\lfloor s v_d\rho^{d/2}\rfloor\). Then the supremum of total diagonal probability from Proposition~\ref{prop:energy} satisfies
\[
 S_n=\frac{s v_d\rho^{d/2}}{1+A_1(s)}+O_{d,s}(\rho^{(d-1)/2}) .
\]
Equivalently, at peak input norm \(2\sqrt\rho\) and support budget \(n\), the order-\(1/2\) Gaussian Sibson capacity is \(\log(v_d\rho^{d/2})+\log(s/[1+A_1(s)])+O_{d,s}(\rho^{-1/2})\). Compared with arbitrary input support, the capacity loss is
\[
 \log\sum_{w\in\Lambda_d^*} e^{-2\pi^2s^{2/d}\|w\|^2}
    +O_{d,s}(\rho^{-1/2}),
\]
where \(\Lambda_d^*\) is the dual lattice. The limiting loss is strictly positive at every finite \(s>0\).
\end{corollary}

\begin{proof}
Scale to \(B_r\) and write \(A=v_d r^d\). Let \(E_n\) be the minimum energy in Proposition~\ref{prop:energy}. Restrict a lattice of density \(s-C/r\) to the ball, where \(C\) is a fixed constant large enough to give a cardinality \(k\le n\) by the fundamental-cell count. Then \(k=sA+O(r^{d-1})\). Its equal-mass energy is at most \([1+A_1(s)]/k\). This establishes \(E_n\le [1+A_1(s)]/(sA)+O(r^{-d-1})\).

Take an energy-minimizing measure \(\mu=\sum_i p_i\delta_{x_i}\), with its positive masses only. Variation between active masses gives \((Gp)_i=E_n\) on the support. For each unit cube containing an active point, its total mass is at most \(e^{d/2}E_n=O(1/A)\): test the Gaussian potential at one such point. Use the auxiliary \(f\) from Lemma~\ref{lem:gaussian-volume} for \(c=1\) at density \(s\). With \(\nu\) the volume measure on the ball, the same boundary estimate now gives \(E_f(\mu,\nu)=b_1+O(r^{-1})\), because each boundary-distance band has mass \(O(r^{d-1}/A)\). We still have \(E_f(\nu,\nu)=A b_1+O(r^{d-1})\). Positivity applied to \(\mu-\nu/A\) yields \(E_f(\mu,\mu)\ge b_1/A-O(r^{-d-1})\).

The Gaussian has diagonal value one and \(f(0)\le1\). Off-diagonal minorization and \(\sum_i p_i^2\ge1/n\) give
\[
 E_n\ge\frac{b_1}{A}+\frac{1-f(0)}{n}-O(r^{-d-1})
 \ge \frac{1+A_1(s)}{sA}-O(r^{-d-1}),
\]
using \(n\le sA\) and \(s b_1-f(0)=A_1(s)\). Apply Proposition~\ref{prop:energy} and take logarithms for the channel formula.

For arbitrary support, finite atomic probabilities are weakly dense and the Gaussian kernel is bounded and continuous on the product ball. Hence the infimum over finite atomic probabilities agrees with the minimum over all probability measures. The normalized volume measure gives energy at most \(b/A+O(r^{-d-1})\), where \(b=(2\pi)^{d/2}\) is the integral of the Gaussian \(G=e^{-\|\cdot\|^2/2}\). A minimizing probability measure exists by compactness. First variation toward each point mass shows its \(G\)-potential is at least its energy, with equality almost everywhere for the minimizing measure because its own average equals the energy. Thus the same local mass bound \(O(1/A)\) holds on each occupied unit cube. Use \(f=G\) in the positive-definite comparison with \(\nu/A\), so the minimizing energy is at least \(b/A-O(r^{-d-1})\). The loss is therefore \(\log[(1+A_1(s))/(sb)]+O(r^{-1})\). Poisson summation for the Gaussian turns the ratio inside the logarithm into the stated dual theta series.
\end{proof}

%% file: bindings.tex
\section{Capacity when the values can be reassigned}\label{sec:binding}
A memory may be designed before its contents are known. Following the all-permutation tests of Guo et al.~\cite{linear} and Tyagi~\cite{tyagi}, fix a codebook of $n$ unit values $v_a\in\mathbb R^m$ and require the same probes and keys to work for every assignment $\pi$. Here the read matrix is the softmax matrix \eqref{eq:prob}. Define
\[
 y_i^\pi=\sum_j P_{ij}v_{\pi(j)},\qquad
 \|y_i^\pi-v_{\pi(i)}\|\le\varepsilon,\qquad
 (v_{\pi(i)}-v_b)^\top y_i^\pi\ge\gamma\quad(b\ne\pi(i)).
\]
The last two inequalities require accurate reconstruction and a positive score margin for every $i,\pi$. The codebook, probes, keys and positive column masses are all fixed before $\pi$ is chosen. Let $N_{\rm bind}$ be the largest feasible $n$ on the key and probe unit balls.

\begin{theorem}[Sharp all-assignment capacity]\label{thm:bind}
Fix $0<\varepsilon,\gamma<1$, let $\rho\to\infty$ with $\rho=O(d)$ and define
\[
 r_*=\min\left\{1,\frac{\varepsilon+\sqrt{\varepsilon^2+4\gamma}}2\right\},\qquad
 \tau_*=\gamma/r_*^2.
\]
Then, along any such sequence,
\begin{equation}\label{eq:bind}
 N_{\rm bind}=(1+o(1))\,\frac{\tau_*^{-1}-1}{E_d(\rho)}
 \quad\text{if and only if}\quad m/\rho\longrightarrow\infty .
\end{equation}
The right side of the capacity formula is an asymptotic upper bound in all value dimensions. If the value codebook must be centered and $m/\rho\to\infty$, the corresponding formula holds with $\tau_*=\max(1-\varepsilon,\gamma)$.
\end{theorem}

In particular the usual $\rho=\sqrt d$ scale permits any value width growing faster than $\sqrt d$ for the unrestricted leading constant. This conclusion uses a single probe per address which is unchanged across assignments. The lift to a common latitude has precedent in linear attention \cite[Lemma 12]{linear}. The role of the latitude here is to optimize the tradeoff between score margin and output error in normalized attention.

\begin{proof}
\emph{Converse.} Set $\bar v=n^{-1}\sum_a v_a$, $r^2=1-\|\bar v\|^2$. A positive margin forces $r>0$ when $n>1$. For a fixed row let $p=P_{ii}$. Under a uniform random permutation the distinct centered value inner products have expectation $-r^2/(n-1)$ and squared norms have expectation $r^2$. Thus
\[
 \mathbb E_\pi\|y_i^\pi-v_{\pi(i)}\|^2=
 \frac{nr^2}{n-1}\left[(1-p)^2+\sum_{j\ne i}P_{ij}^2\right]\ge r^2(1-p)^2.
\]
The expected score gap against label $\pi(j)$ for $j\ne i$ equals $nr^2(p-P_{ij})/(n-1)$. Choose the largest off-diagonal entry, at least $(1-p)/(n-1)$. Then
\[
 p\ge 1-\varepsilon/r,\qquad p\ge\gamma/r^2-O(1/n).
\]
Here $r^2\ge (1-1/n)\gamma$. The maximum of $1-\varepsilon/r$ and $\gamma/r^2$ has a unique minimum on $(0,1]$, at $r_*$, with value $\tau_*$. In the centered case $r=1$. Apply Theorem~\ref{thm:cap} first at each fixed target slightly below the resulting threshold and then approach it from below.

\emph{Construction.} Assume $m/\rho\to\infty$. Write $E=E_d(\rho)$, $E_2=E_d(2\rho)$, $\lambda=\sqrt{E/E_2}$. We have $\lambda\to\infty$. For $\rho=o(d)$ use $1\le M_d(s)\le e^{s^2/(2d)}$. For $\rho/d\to\alpha>0$ use \eqref{eq:lap} and strict increase of $\alpha-F(\alpha)$. This also gives $\log(1/E)=\Theta(\rho)$ by subsequences. Take even $n$ a fixed small fraction below $(\tau_*^{-1}-1)/E$, using the corresponding threshold in each case. Minimize total pair energy on the sphere for $G+\lambda G^2$, with the square taken entrywise. Replacing any single point by a random uniform point shows that every row satisfies
\[
 \sum_{j\ne i}(G_{ij}+\lambda G_{ij}^2)\le(n-1)E(1+1/\lambda).
\]
Tied probes and equal masses give $P_{ij}=G_{ij}/\sum_kG_{ik}$. Therefore $p$ exceeds the desired threshold by a fixed positive amount, and $\sum_{j\ne i}P_{ij}^2=O(1/\lambda)$ uniformly in $i$.

Choose $n/2$ independent sign vectors in $\mathbb R^{m-1}$ with entries $\pm1/\sqrt{m-1}$ and include their antipodes. With positive probability, the largest inner product between distinct vectors is at most $\eta=\sqrt{6\log n/(m-1)}=o(1)$, by the exponential tail bound for sums of independent signs and a union bound. Call these vectors $u_a$. Positivity of the probabilities gives, simultaneously for all bindings,
\[
 \left\|\sum_{j\ne i}P_{ij}u_{\pi(j)}\right\|^2
 \le\sum_{j\ne i}P_{ij}^2+\eta(1-p)^2=o(1).
\]
Set $v_a=(\sqrt{1-r^2},r u_a)$ with $r=r_*$, or $r=1$ for the centered case. Row normalization cancels the shared coordinate. The reconstruction error is at most $r(1-p+o(1))$, while the score margin is at least $r^2(p(1-\eta)-o(1))$. Both meet their requirements. The distance to every wrong label is at least $r\sqrt{1+p^2-2p\eta}-o(1)\ge r-o(1)>\varepsilon$, which also gives strict exclusion. Taking the relative fraction arbitrarily small proves achievability.

\emph{Necessity of the value width.} Suppose the unrestricted asymptotic equality holds. Then $p_{\min}\to\tau_*$ by the converse and Theorem~\ref{thm:cap}. Any fixed increase in the threshold reduces the available leading constant. Uniqueness of the minimizer gives $r\to r_*$. Pick a row attaining $p_{\min}$, and any other column $j$. Place labels $a,b$ at these two positions and compare to the permutation that swaps them. Adding the two margin inequalities cancels every remaining label and gives
\[
 (p_{\min}-P_{ij})(1-v_a^\top v_b)\ge\gamma.
\]
Thus every distinct inner product is at most $1-\gamma/p_{\min}=\|\bar v\|^2+o(1)$. Averaging in $b$ shows $v_a^\top\bar v\le\|\bar v\|^2+o(1)$ uniformly. Their mean is exactly $\|\bar v\|^2$, so after removing $o(n)$ indices we have equality up to uniform $o(1)$ on the rest. For example, remove negative deviations exceeding the square root of a uniform upper bound on the positive deviations. Centering and normalizing the remaining vectors now yields $(1-o(1))n$ unit vectors with maximum inner product $o(1)$, since their centered norms tend uniformly to $r_*>0$.

Such a code has $\log n=o(m)$. Bounded $m$ is impossible by compactness. Fix $t\in(0,1)$. In any cap $u^\top e\ge t$, projection onto $e^\perp$ gives vectors of length at most one with pairwise inner products at most $-t^2/2$ eventually. Nonnegativity of the squared length of their sum bounds the cap size by $1+2/t^2$. The expected count for a random $e$ is $(1-o(1))n\exp\{(m/2)\log(1-t^2)+o(m)\}$ by integrating the sphere coordinate density. Let $t\downarrow0$. Since $\log n=\Theta(\rho)$, the necessity follows.
\end{proof}

\paragraph{Finite certificates for every binding.}
Use the 5,904- and 58,348-key designs of Table~\ref{tab:cert} (Appendix~\ref{sec:codes}) as their own value codebooks. For group count $g$, the matrix $V$ of value columns has $VV^\top\preceq 2gI$ since each signed basis contributes at most $2I$. The antipodal pairs give $\sum_a v_a=0$. For a row with target mass $p$ set $b=(1-p)/(n-1)$. Subtract $b$ from each off-target probability. Then
\[
 y_i^\pi=(p-b)v_{\pi(i)}+z,\qquad
 \|z\|^2\le 2g\left[\sum_{j\ne i}P_{ij}^2-(1-p)^2/(n-1)\right].
\]
Let $\mu$ bound the largest off-target dot product. The total unnormalized off-target exponential weight is at least $L=n-2+(n-2d)(\cosh(1)-1)$. Indeed, all but at most $2d$ rows are in other groups. There each signed real pair or four-phase orbit has mean squared logit one, so its mean exponential is at least $\cosh(1)$ by convexity of $x\mapsto\cosh\sqrt{x}$ on the nonnegative line. The target group contributes one per orthogonal row. The squared off-target weights sum to at most $nC$, where $C=\cosh(2\rho\mu)$ for real signed bases and $C=(1+\cosh(2\rho\mu))/2$ for the four-phase code. For the latter, bound the phase average by expanding $\cosh$ and using $\cos^{2k}\theta+\sin^{2k}\theta\le1$ for $k\ge1$. The remaining members of the target group have nonpositive scores. Hence
\[
 \|z\|\le\Delta=\frac{\sqrt{2g[nC-L^2/(n-1)]}}{e^\rho+L}.
\]
The error is at most $1-p+b+\Delta$ and the gap against label $b'$ is at least $(p-b)x-\sqrt{2x}\Delta$ for $x=1-v_{\pi(i)}^\top v_{b'}$. This lower bound increases on $x\ge 1-\mu$ in both rows since $p-b>\Delta$ and $\mu\le1/2$. We evaluate it at $1-\mu$. The following bounds use the certified thresholds and outward rounding. They apply to exact arithmetic at matching queries.

\begin{center}\small
\begin{tabular}{rrrrrrr}
\toprule
Width & Records & $g$ & $\mu$ & $\Delta$ at most & Error at most & Margin at least\\
\midrule
128 & 5,904 & 24 & $1/8$ & .009141 & .109158 & .775393\\
256 & 58,348 & 114 & $1/16$ & .000481 & .010481 & .927467\\
\bottomrule
\end{tabular}
\end{center}
These are guarantees over all $n!$ bindings of the fixed value code. They impose substantial structure on both keys and values. Neither arbitrary learned value vectors nor general text recall inherit these bounds.

%% file: finite-leech-binding.tex
\subsection{Exact finite reconstruction and value-width rigidity}\label{sec:finite-leech-binding}
The Leech construction can be compared against every possible design at the same cardinality. For unit values in the real space \(\mathbb R^m\), prescribe the dispersion
\[
 \sigma^2=1-\left\|\frac1N\sum_{j=1}^N v_j\right\|^2,\qquad 0<\sigma\le1.
\]
Centered values have \(\sigma=1\). Fixing a positive dispersion prevents the reconstruction error from being reduced simply by clustering all values together.

\begin{proposition}[Exact minimax elimination of the value codebook]\label{prop:finite-minimax-values}
For any real \(N\times N\) read matrix \(P\) with \(N\ge2\) whose rows sum to one, a regular simplex on a common latitude simultaneously minimizes the worst reconstruction error and maximizes the worst identification margin over all unit value codebooks of prescribed dispersion \(\sigma\), with unrestricted width. The optimal squared error and margin, respectively, are
\[
 \frac{N\sigma^2}{N-1}\max_i\!\left[(1-P_{ii})^2+\sum_{j\ne i}P_{ij}^2\right],
 \qquad
 \frac{N\sigma^2}{N-1}\min_{i,\ j\ne i}(P_{ii}-P_{ij}).
\]
This includes read matrices with negative entries.
\end{proposition}
\begin{proof}
Write \(u_j=v_j-\bar v\). Under a uniform assignment, the mean of \(\|u_{\pi(i)}\|^2\) is \(\sigma^2\), and the mean of \(u_{\pi(i)}^\top u_{\pi(j)}\) is \(-\sigma^2/(N-1)\) for \(i\ne j\). The row-sum condition cancels \(\bar v\) from the reconstruction difference. Its squared norm, averaged over assignments, is the first formula without the maximum. In the margin against the value at position \(j\), the term from \(\bar v\) has zero mean and the centered terms give the second formula without the minimum. Worst-case error is at least the largest row mean, and worst-case margin is at most the smallest ordered-pair mean. A common-latitude simplex makes those two means exact for every assignment, since its centered Gram matrix is invariant under every permutation and its centroid is orthogonal to every centered value.
\end{proof}

We now optimize the read matrix over all choices of keys, probes, and masses. Let \(n_0=196{,}560\). Write \(a,b\) for the sums of the off-diagonal Gaussian odds and their squares in a row of the unit Leech shell at scale \(\rho\), and put
\[
 \epsilon_0^2=\frac{n_0}{n_0-1}\frac{a^2+b}{(1+a)^2},
 \qquad q_0=e^{-\rho/2}.
\]

\begin{theorem}[Exact finite Leech optimum]\label{thm:finite-leech-binding}
Suppose \(d=24\) and \(21.358873\le\rho\le21.359100\). At cardinality \(n_0\), among designs of any value width and prescribed dispersion \(\sigma\), the minimum worst-case reconstruction error over the fixed address probes and all bijections assigning the fixed value codebook to keys is \(\sigma\epsilon_0\). No design with more records and the same dispersion attains this error. The conclusions allow arbitrary positive column masses and independent unit-ball keys and probes.

At the \(n_0\)-record optimum the keys and probes coincide on an orthogonal image of the Leech shell, the column masses are equal, and the values have the Gram matrix of a regular simplex lifted to a common latitude. The minimum value width for equality is \(196{,}559\) if \(\sigma=1\), and \(196{,}560\) if \(0<\sigma<1\). Each smaller fixed width has a strict minimax error gap at cardinality \(n_0\). At every such optimizer the worst-case identification margin is exactly
\[
 \frac{n_0}{n_0-1}\,\sigma^2\frac{1-q_0}{1+a}.
\]
At \(\rho=21.35888\), the normalized error \(\epsilon_0\) is in \((0.10000979536,0.10000979538)\). Every larger bank has normalized error strictly above \(0.1000102\).

In particular, for every rational or real scale \(21.359094\le\rho\le21.359098\), exactly \(196{,}560\) records are possible at reconstruction tolerance \(0.1\sigma\). There is a unique scale \(\rho_{.1}\in(21.359092,21.359094)\) where \(\epsilon_0=0.1\). At \(\rho_{.1}\) the same exact count holds and the value-width rigidity applies at the \(0.1\sigma\) tolerance.
\end{theorem}

This optimality statement concerns both the read geometry and the value codebook. The previous calculation in Theorem~\ref{thm:shellexact} gives the worst error of a particular 24-dimensional value codebook. Theorem~\ref{thm:finite-leech-binding} minimizes over all widths and shows that no low-width codebook can achieve that minimum. The proof combines the all-assignment criterion~\cite{linear}, a new boundary principle for a sum of two Gaussians, and spherical universal optimality~\cite{cohn}. The rational enclosures use the exact shell multiplicities.

%% file: binding-density.tex
\subsection{Exact reconstruction density in fixed dimension}\label{sec:binding-density}
Theorem~\ref{thm:bind} treats growing key dimensions. At a fixed key dimension, individual off-address weights need not vanish at capacity. Guo et al.'s all-assignment criterion~\cite{linear} then leads to a combination of two Gaussian energies. The same lattice is optimal for both energies, and higher Gaussian powers determine the largest compatible identification margin.

Let \(d\in\{1,2,8,24\}\) be fixed and use the lattice sums \(A_c(s)\) in Lemma~\ref{lem:gaussian-volume}. Define \(s_\varepsilon\) by
\[
 {\cal E}(s_\varepsilon)=\varepsilon,\qquad
 {\cal E}(s)=\frac{\sqrt{A_1(s)^2+A_2(s)}}{1+A_1(s)},\qquad
 \Gamma(s)=\frac{1-\exp[-\ell_d^2/(2s^{2/d})]}{1+A_1(s)},
\]
where \(\ell_d=\min_{v\in\Lambda_d\setminus\{0\}}\|v\|\). Take the value codebook to consist of centered unit vectors, and let \(N_{\rm cen}(d,\rho,\varepsilon,\gamma;m)\) denote the all-permutation capacity under the reconstruction and margin inequalities in Section~\ref{sec:binding}, with \(\gamma=0\) here denoting reconstruction alone. Write \(N_{\rm cen}\) without \(m\) when value width is unrestricted.

\begin{theorem}[Reconstruction density and compatible margin]\label{thm:binding-density}
Fix \(0<\varepsilon<1\). There is a unique \(s_\varepsilon>0\). For every fixed \(0\le\gamma\le\Gamma(s_\varepsilon)\),
\[
 N_{\rm cen}(d,\rho,\varepsilon,\gamma)
 =v_d s_\varepsilon\rho^{d/2}+O_{d,\varepsilon}(\rho^{(d-1)/2})
 \qquad(\rho\to\infty).
\]
If \(m/\log\rho\to\infty\), the same leading constant holds at that width. For any fixed \(\gamma>\Gamma(s_\varepsilon)\), the limsup of the capacity divided by \(v_d\rho^{d/2}\) is strictly less than \(s_\varepsilon\), even with unrestricted width. All upper bounds allow untied probes and arbitrary positive column masses.
\end{theorem}

The result separates the roles of the first two powers of the off-address weights from that of the largest individual weight. The proof first controls the average of the first two powers through the sharp Gaussian minorants. At capacity, the resulting inequality also forces the first power sum to concentrate across rows. The higher Gaussian powers then show that any stronger margin would fail. Appendix~\ref{app:binding-density} gives the proof.

For example, in dimension two with \(\varepsilon=0.1\), direct evaluation of the triangular-lattice series gives \(v_2s_\varepsilon\approx0.445157\) and \(\Gamma(s_\varepsilon)\approx0.891988\). These are asymptotic constants at fixed dimension. An exact rational calculation gives \(0.89198764<\Gamma(s_\varepsilon)<0.89198767\) in this example. The companion script \texttt{binding\_density.py} bounds the Gaussian series tail and evaluates the constants.

%% file: flagship-diagnostics.tex
\section{Probability floors in finite precision}\label{sec:replica}
We use two designed dictionaries to measure how numerical error changes the addressability guarantee. The A100-SXM4-80GB and L4 gave the same probability-floor counts on the 5,904-record bank. Both matching probes and keys were stored in BF16 and the structured scores were computed in FP32.
\begin{table}[ht]
\centering\small
\caption{Rounding on the 5,904-address bank. Each row was evaluated on every matching key on each device. Logit error is the largest absolute difference from dense FP32 scoring on the same effective inputs.}\label{tab:precision}
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Unit normalization & Passed & Min.\ probability & Mean probability & Logit error\\
\midrule
None & 3,188 & .896550 & .899971 & $7.63\cdot10^{-6}$\\
Keys only & 3,188 & .898381 & .900014 & $1.82\cdot10^{-5}$\\
Probes only & 3,188 & .898252 & .900013 & $1.82\cdot10^{-5}$\\
Both & \textbf{5,904} & \textbf{.900036} & .900048 & $1.91\cdot10^{-6}$\\
\bottomrule
\end{tabular*}
\end{table}

An independent CPU experiment imposed just the observed BF16 lengths on the original directions. It reproduced the same 2,716 threshold failures without changing a single pass indicator relative to full BF16 rounding. All matching probes still selected the right top-one record. This distinguishes failures of probability concentration from lost addresses. The remedy has limits. At a random tangent deflection of .01 radians, only 2,896 normalized probes passed in the 5,904-row bank, compared with 2,974 in ideal-direction FP32. By contrast, at .085 radians on the more robust 5,632-row bank, renormalization raised the pass count from 3,570 to 5,632. Each CPU condition used one fixed random tangent per row, and the A100 FP64 angular stress test matched all four rows of Table~\ref{tab:angles} (Appendix~\ref{sec:codes}) with 22,016 passing probes.

\subsection{Exhaustive check of the 196,560-record construction}\label{sec:shellgpu}

A certification in real arithmetic with a probability margin of $3.28\cdot10^{-7}$ is vulnerable to storage and summation error. We constructed the Leech shell in integer coordinates before multiplying by $1/\sqrt{32}$. Its three coordinate shapes have 1,104, 97,152 and 98,304 rows. The first uses two entries of magnitude four. The second uses eight entries of magnitude two on a weight-eight support of the extended binary Golay code, with even sign parity. The last starts with one $-3$ and 23 ones and applies the sign changes of that code. We checked that the rows are distinct and have squared length 32. The CPU orbit checks in Theorem~\ref{thm:shellexact} cover these same rows.

\paragraph{Threshold test.}
The A100-80 evaluated every ordered query--key pair in blocks of at most 512 probes. One pass contains $196{,}560^2=38{,}635{,}833{,}600$ dot products. For integer coordinates, FP32 products and all partial sums are exact at this dimension. Each row's full histogram was checked at inner products $-32,-16,-8,0,8,16,32$ before rescaling. We also tested storing coordinates already divided by $\sqrt{32}$ in BF16 and optionally renormalizing both operands in FP32. In each case the matching probability was computed as the reciprocal sum of exponentials after subtracting the matching logit. These tests score addresses. The value-assignment guarantees are checked separately in exact arithmetic.

\input{shellprecision}

\FloatBarrier

%% file: shellprecision.tex
\begin{table}[ht]
\centering\small
\caption{Exhaustive confidence checks on the A100-80 at $\rho=21.35888$. Each row tests 196,560 matching probes. Native compares with the nearest FP32 value to $0.90$. Strict converts the computed probabilities to FP64 before comparison with $0.90$. The FP64 reference uses integer dot products.}\label{tab:shellprob}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Key representation & Reduction & Minimum & Passed & Missed\\
\midrule
Integer & FP64 reference & .900000328 & 196,560 & 0\\
Pre-scaled BF16 & FP32, native & .899218798 & 98,304 & 98,256\\
BF16, renormalized & FP32, native & .899649858 & 98,304 & 98,256\\
Integer & FP32, native & .899999678 & 194,883 & 1,677\\
Integer & FP32, strict & .899999678 & 187,537 & 9,023\\
Integer & Separate winner, strict & .900000274 & 196,560 & 0\\
Packed four-bit & Tiled FP32, strict & .899999678 & 195,162 & 1,398\\
Packed four-bit & Separate winner, strict & .900000274 & 196,560 & 0\\
\bottomrule
\end{tabular*}
\end{table}
Every integer histogram agreed with the predicted counts. All three dense banks retrieved the right index every time. Yet the margin was small enough for a comparison convention to change 7,346 verdicts on identical FP32 probabilities. The nearest FP32 threshold is $0.8999999761581421$. The strict test in Table~\ref{tab:shellprob} compares these FP32 probabilities to $9/10$, though neither test undoes summation rounding.

\paragraph{A reduction that preserves the observed guarantee.}
Let $s_j$ be the scores and find $i=\arg\max_j s_j$ without using the correct label. Sum $T=\sum_{j\ne i}\exp(s_j-s_i)$ first, then compute $1/(1+T)$. Removing the unit term while accumulating the small contributions reduces the absolute rounding error that matters here. The largest observed dense $T$ was $0.111110807$ rounded to nine decimal places, below $1/9$. The result also passed when first grouping adjacent weights in sets of 16.

For the packed test each tile reports its maximum, its full sum relative to that maximum and its sum excluding local maximizers. Only the globally winning tile uses the latter sum. The other tiles retain all terms and are rescaled to the global maximum. There was exactly one winning tile on every probe. The matching key is unique for the exact shell with a logit gap of $\rho/2$ to its closest competitor. For general inputs with ties, omit just one selected maximum. In a separate output check using one bank of random unit vectors rounded to BF16 (seed 1931), the maximum Euclidean discrepancy of the rounded packed output from the dense FP32 calculation was .002794 or less across all probes. The result is an exhaustive test of this code and these addresses, not a general FP32 error bound.

%% file: asymptotic.tex
\section{Uniform high-dimensional converse}\label{app:limit}
We prove the upper bound in Theorem~\ref{thm:cap}. The difficulty is the diagonal. A lower bound on total energy alone leaves a factor $1/(1-\tau)$ in the answer. We need a nearly optimal lower bound on the \emph{off-diagonal} energy.

\paragraph{The regime $\rho/d\to0$.}
For odd $L$ put $P_L(u)=\sum_{j=0}^L u^j/j!$ and $A_L(u)=\EE P_L(u U_1)$. Let $r=\|x\|$, $s=\|y\|$ and $c(r)=A_L(\rho)/A_L(\rho r)$. We claim
\[
 H(x,y)=e^{-\rho}c(r)c(s)P_L(\rho x^\top y)
\]
is a positive semidefinite minorant of $G$ for $\rho\le d$. The odd Taylor polynomial lies below the exponential everywhere, and its nonnegative coefficients give tensor-power features. Consecutive coefficients of $u^{2j}$ in $A_L$ have ratio $[2(j+1)(d+2j)]^{-1}$. This follows by factoring a standard Gaussian into independent radius and direction and comparing even moments. Thus $A_L'(u)/A_L(u)\le u/d$ for $u\ge0$. Integrating gives $\log c(r)\le\rho^2(1-r^2)/(2d)\le\rho(1-r^2)/2$, proving the minorant claim. Negative polynomial values cause no problem.

If $P_{L-1}(\rho)/P_L(\rho)\ge\rho/d$, the diagonal is bounded above by $h=e^{-\rho}P_L(\rho)$. Indeed the logarithmic derivative of the diagonal, divided by $2\rho$, is
\[
 rP_{L-1}(\rho r^2)/P_L(\rho r^2)-A_L'(\rho r)/A_L(\rho r).
\]
It is nonnegative because the proportion of the final term in $P_L$ increases with its nonnegative argument. Averaging rotations of any probability law cannot increase its $H$ energy by convexity of the squared norm of the feature mean. The average kernel between radii $r,s$ is at least $h_0=e^{-\rho}A_L(\rho)$, since
\[
 A_L(\rho rs)A_L(\rho)\ge A_L(\rho r)A_L(\rho s).
\]
This is the nonnegative covariance of $r^j$ and $s^j$ when $j$ is sampled proportionally to the terms of $A_L(\rho)$. Applying the result to the empirical midpoint law in \eqref{eq:amgm} gives $n^2 h_0-nh\le nR$.

Choose odd $L\sim \rho/2$. The derivative condition eventually holds as $P_{L-1}(\rho)/P_L(\rho)\ge L/(L+\rho)$. The diagonal $h$ is a Poisson lower tail tending exponentially to zero. The relative tail of $A_L(\rho)$ in $M_d(\rho)$ is bounded by
\[
 e^{-L} M_d(e\rho)/M_d(\rho)\le \exp(-L+e^2\rho^2/(2d))=o(1).
\]
The last inequality follows from the coefficient ratios. Consequently $n\le (1+o(1))R/E_d(\rho)$. For $\rho=\sqrt d$, the same ratios and dominated convergence of the series give $M_d(\sqrt d)\to e^{1/2}$.

\paragraph{The regime $\rho/d\to\alpha\in(0,\infty)$.}
Write $t_\alpha/(1-t_\alpha^2)=\alpha$ for the unique solution in $(0,1)$ and $F(\alpha)=\alpha t_\alpha+\tfrac12\log(1-t_\alpha^2)$. Then
\begin{equation}\label{eq:lap}
 d^{-1}\log M_d(\rho)\longrightarrow F(\alpha),
 \qquad M_d'(\rho)/M_d(\rho)\longrightarrow t_\alpha.
\end{equation}
Indeed the tilted density on $[-1,1]$ is proportional to $\exp(\rho t)(1-t^2)^{(d-3)/2}$. Factoring out $d-3$ in the exponent gives an interior maximum, with a strict gap outside every fixed neighborhood of $t_\alpha$ and a uniform fall to minus infinity at the endpoints. The normalizer of the untilted coordinate law grows only polynomially. Integrating over an arbitrarily small fixed neighborhood and its complement gives both limits. For $\rho=\alpha d$ exactly, the ordinary Laplace expansion with curvature $(1+t_\alpha^2)/(1-t_\alpha^2)^2$ and density multiplier asymptotic to $\sqrt{d/(2\pi)}$ gives
\[
 E_d(\rho)\sim \exp\{d[F(\alpha)-\alpha]\}/\sqrt{1-t_\alpha^4}.
\]

\begin{lemma}[Shell bound]\label{lem:shell}
Suppose $u_i$ are probability masses at labeled points $z_i\in\Ball^d$, with Gaussian energy at most $e^{o(d)}E_d(\rho)$. Then $\sum_{i\ne j}u_i u_j G_{ij}\ge (1-o(1))E_d(\rho)$.
\end{lemma}
\begin{proof}
Choose $r_0<1$ with $r_0^2>t_\alpha$. Mass at radii below $r_0$ is exponentially small. Lift those points to the sphere of radius $r_0$ in dimension $d+1$ by adding coordinate $\sqrt{r_0^2-\|z_i\|^2}$. Distances can only increase. By rotational averaging, the Gaussian energy of the lifted conditional law is at least $e^{-\rho r_0^2}M_{d+1}(\rho r_0^2)$, since the Gaussian kernel is positive semidefinite by its power series with radial factors. This lower bound is exponentially larger than $E_d(\rho)$ by \eqref{eq:lap} and $\frac{\dd}{\dd\alpha}(\alpha-F(\alpha))=1-t_\alpha>0$. Multiplying by the square of the discarded mass proves the claim.

On the remaining shell choose $t_\alpha<\beta<r_0^2$ and odd $L$ with $L/\rho\to\beta$. Use the minorant
\[
 e^{-\rho(r^2+s^2)/2}P_L(\rho x^\top y).
\]
Its diagonal is the probability of a Poisson count of mean $\rho r^2$ being at most $L$, uniformly exponentially small. Its energy decreases weakly upon rotational averaging. For $u=\rho rs$, the relative tail in $A_L(u)$ is at most $e^{-aL}M_d(e^a u)/M_d(u)$ for any fixed $a>0$. The ratio increases in $u$ by log convexity and monotonicity of $M_d$. At $u=\rho$ the limiting log bound divided by $d$ is $-a\alpha\beta+F(e^a\alpha)-F(\alpha)$, whose derivative at zero is $\alpha(t_\alpha-\beta)<0$. Small fixed positive $a$ therefore gives an exponentially small relative tail.

Finally $e^{-\rho(r^2+s^2)/2}M_d(\rho rs)$ decreases in each radius on the shell for large $d$. Its log derivative divided by $\rho$ in $r$ is at most $-r_0+t_\alpha+o(1)<0$ by \eqref{eq:lap}. Its minimum is $E_d(\rho)$. The shell has mass $1-o(1)$. Removing its diagonal costs at most $e^{-\Omega(d)}\sum_i u_i^2=o(E_d(\rho))$, since the squared masses sum to at most the original Gaussian energy.
\end{proof}

Apply the lemma to $u_i=b_i/B$ from \eqref{eq:odds} along any sequence on which $BE_d(\rho)$ stays bounded below and $\max_i b_i\le e^{o(d)}$. The off-diagonal energy is at most $1/B$ and the diagonal is at most $\max_i b_i/B$. Hence $BE_d(\rho)\le1+o(1)$. Common fixed targets give the desired converse. The two regimes cover every subsequence with a bounded ratio $\rho/d$ after taking a convergent subsequence, which completes the proof.

\paragraph{A second consequence.}
Uniformly in the atom budget $n$, the minimum energy is $(1+o(1))(1/n+E_d(\rho))$ in these regimes. The expected energy of $n$ equal-weight uniform sphere points gives the upper bound. If $nE_d(\rho)\to0$, the diagonal alone suffices. Otherwise pass to a subsequence on which $nE_d(\rho)$ stays bounded below. Apply Lemma~\ref{lem:shell} to an energy minimizer, or in the sublinear regime apply the earlier polynomial minorant and subtract $h\sum_i u_i^2=o(E_d(\rho))$. Add the true diagonal lower bound $1/n$. Proposition~\ref{prop:energy} then yields the reciprocal asymptotic for the maximum total sensitivity.

%% file: construction.tex
\section{Finite certificates and robust structured keys}\label{sec:codes}
At finite width we combine two methods. For an upper bound, fit an odd-degree Hermite polynomial to the exponential, matching values and first derivatives at rational nodes. The interpolation remainder is nonnegative. After a radial correction the polynomial yields a positive semidefinite minorant of the Gaussian kernel, including for points inside the ball. For a lower bound, construct codes using mutually unbiased bases (MUBs). In dimension $q$, a vector from one complex basis and a vector from another have inner product of modulus $1/\sqrt q$. Phases matter because softmax depends on the entire sum of exponentials. Appendix~\ref{app:mub} supplies the constructions and rational enclosures.

\begin{table}[ht]
\centering\small
\caption{Selected certified address counts at $\rho=\sqrt d$. The upper endpoint permits untied probes and positive column weights. The tabulated banks use equal masses. We improve two counts below by choosing unequal masses. The gap is relative to the upper endpoint.}
\label{tab:cert}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrlrrr@{}}
\toprule
$d$ & Target & Lower construction & Achieved & Upper & Gap\\
\midrule
64 & 99\% & Simplex & 38 & 38 & 0\\
128 & 90\% & 24 complex bases, four phases & 5,904 & 6,119 & 3.51\%\\
128 & 99\% & 3 complex bases, four phases & 604 & 692 & 12.72\%\\
128 & 99.9\% & Simplex & 93 & 93 & 0\\
256 & 99\% & 114 real bases, both signs & 58,348 & 58,756 & 0.69\%\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{A uniform angular margin}
The preceding count measures retrieval at one probe per record. To model imperfect probes, suppose that all unit queries within angle $\eta$ of the intended direction must succeed. We obtain both a general obstruction and explicit robust designs.

\begin{proposition}[A necessary condition for angular robustness]
Let $d\ge2$. If each target holds on the spherical cap of half-angle $\eta\in[0,\pi/2)$ around a unit probe, then the same targets are feasible at scale $\rho\cos\eta$ on the original dictionary.
\end{proposition}
\begin{proof}
For the $i$th target its reciprocal probability is a positive sum of exponentials of linear forms in the probe, hence convex. Take a pair on the rim with opposite tangent components. Their average is $\cos\eta$ times the nominal probe. Jensen's inequality gives the claim.
\end{proof}

For a constructive counterpart take $m$ complete complex MUBs in $\mathbb C^{64}$ with the fourth-root phases of Appendix~\ref{app:mub}. Rotate basis $a$ by $\theta_a=\pi a/(2m)$, include $u,-u,iu,-iu$ for every basis vector $u$, and concatenate real and imaginary parts. Each group consists of both signs of an orthonormal basis of $\mathbb R^{128}$. Each record has a matching unit query $k_i$. In this subsection let $\rho=\sqrt{128}$ and $A=\sqrt2$. Define
\[
 W(\theta)=\tfrac12[\cosh(A\cos\theta)+\cosh(A\sin\theta)],\qquad
 C_m=255+256\sum_{a=1}^{m-1}W(\theta_a).
\]
\begin{theorem}[All directions in a cap]\label{thm:robust}
For any record $i$ and any unit probe at angle at most $\eta<\pi/2$ from $k_i$, put $t=\rho\sin\eta$. Then
\begin{equation}\label{eq:rob}
 P_{ii}\ge
 \left[1+e^{-\rho\cos\eta}
 \left(C_m+[2+2(m-1)\cosh A](e^t-1-t)\right)\right]^{-1}.
\end{equation}
In particular 5,632 records each retain at least 90\% probability at every angle up to $0.085$ radians.
\end{theorem}
\begin{proof}
Write a probe as $c k_i+s v$ with $v$ unit and orthogonal to $k_i$, $c=\cos\alpha$, $s=\sin\alpha$, $0\le\alpha\le\eta$. At $c k_i$ the off-target exponential sum is at most $C_m$. In the target group there are 254 orthogonal vectors and an antipode. Each other group contributes through $W$ with $A$ replaced by $cA$, which can only lower that contribution.

The tangential derivative vanishes \emph{at every} $c k_i$. To see this, identify the target with a complex vector $u$ and reindex each other basis by phases among the four already included. Its coefficients at $u$ then have a common phase $\delta$, the relative basis angle modulo $\pi/2$, and common modulus $1/8$. If $f_\ell$ are these rephased vectors, write $u=e^{i\delta}\sum_\ell f_\ell/8$. The real gradient vector, up to a common scalar, contributed by the group is
\[
 e^{-i\delta}\big[\sinh(cA\cos\delta)+i\sinh(cA\sin\delta)\big]u.
\]
The bracket with its phase factor is periodic modulo $\pi/2$, and negating $\delta$ conjugates that factor. The relative angles are invariant under negation, so their sum is real. The own-group contribution is parallel to $u$ as well. The full first-order term in direction $v$ is zero.

For $|z|\le1$ and $0\le t'\le t$, Taylor's series gives $e^{t'z}\le1+t'z+z^2(e^t-1-t)$. Use $z=v^\top k_j$ and $t'=\rho s$. The own-group weighted sum of $z^2$ is two. In every other signed orthonormal basis pairing opposite signs bounds the sum by $2\cosh A$ since each absolute radial logit is at most $A$. Dividing by the target score, at least $e^{\rho\cos\eta}$, proves \eqref{eq:rob}.
\end{proof}
For integer $m\ge20$, averaging the equally spaced four-phase angles integrates every trigonometric polynomial of degree 47 exactly. The uniform exponential remainder used in Appendix~\ref{app:mub} thus bounds $C_m$. We also use $\sin\eta\le\eta$ and $\cos\eta\ge1-\eta^2/2$. Table~\ref{tab:angles} distinguishes these exact rational lower enclosures from finite numerical stress tests.
\input{angle_table}
\input{improvedcap}
\input{partial128}
\input{pairs}

\subsection{A sharp capacity for signed real bases}\label{sec:partial256}
\input{partial256}
\input{occupancy}
\input{tilt}
\input{radial}
\input{sharper}

\subsection{Synthetic tests on an A100}
The hardware experiments below test 128-dimensional equal-weight banks (random spherical banks, the 5,904-row bank, and the 604-row bank). The weighted constructions above are mathematical results. We first fixed five sets of independent spherical keys at each of three sizes and used matching probes in 128 dimensions. Applying 32 power iterations to the off-diagonal part of the fixed score-ratio matrix equalizes diagonal probabilities. Subtracting the identity preserves the positive eigenvector. With 5,504 rows, the number of individual targets meeting 90\% rose from 17,272/27,520 to 27,520/27,520. All five designs passed every target, compared with none before balancing. Iteration alone took a median 6.23 ms, excluding matrix construction. With a random tangent rotation of 0.05 radians, none of the 27,520 balanced probes met 90\%. Reducing the row count to 5,376 preserved all 26,880 perturbed successes. At 5,568 rows no balanced clean probe passed. Optimizing the minimum can reduce the number above an unattainable threshold.

For the explicit 5,904-row construction in Table~\ref{tab:cert}, the minimum clean FP64 probability was $0.90003677$. Rounding both sides to BF16 and promoting them to FP32 for scoring left only 3,188 successes. Renormalizing each rounded vector in FP32 restored all 5,904, with minimum $0.90003633$. A 0.05-radian random tangent rotation caused every FP64 probe to fall below target. The 604-row design at 99\% also lost every success after the same perturbation. These are probability thresholds. A mass slightly below 90\% can still rank the correct address first.

\subsection{Executing the designed dictionary}
Signed binary character rows allow multiplication by a Walsh--Hadamard transform after a coordinatewise phase adjustment. For $m$ groups the score work is $O(md\log d)$ and the stored coefficient arrays are $O(md)$, versus $O(nd)$ for a dense table. Values remain dense. The fast transform is classical \cite{kerdock}. The restricted dictionary and its certified capacity are crucial to this comparison.

The storage and operation counts follow from the transform identities in Appendix~\ref{app:mub-walsh}. Replacing a learned head's keys with this dictionary would require changing how addresses are assigned.
\FloatBarrier

%% file: angle_table.tex
\begin{table}[ht]
\centering\small
\caption{Robust dictionaries at $d=128$. The certificate is rounded down. Each of the independent CPU and GPU checks samples one tangent per target and then runs 12 projected updates, in FP64. Each step takes the normalized tangent component of the off-target exponential gradient at fixed angle. It need not find the worst direction.}
\label{tab:angles}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
Groups & Records & Radians & Certified floor & CPU stress & A100 stress\\\midrule
20 & 5,120 & .145 & .90003698 & .902164 & .902161\\
21 & 5,376 & .119 & .90002574 & .901284 & .901286\\
22 & 5,632 & .085 & .90010296 & .900650 & .900650\\
23 & 5,888 & .024 & .90001262 & .900054 & .900054\\
\bottomrule
\end{tabular*}
\end{table}

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{capacity_plot.pdf}
\caption{Robustness versus address count. Left, equation~\eqref{eq:rob} for four complete-group dictionaries. The dots mark certified angles. Right, the average of the minimum diagonal probabilities over five independently drawn spherical dictionaries at each size. Vertical ranges span seeds. The noise is a random tangent rotation of 0.05 radians after fitting. The horizontal rule marks 90\%.}\label{fig:robust}
\end{figure}

%% file: improvedcap.tex
\subsection{A two-sided bound on angular tolerance}\label{sec:angular-bracket}

For the same complete groups we can nearly determine the critical angle.
Two observations improve the estimate. Orthogonality between the spaces of
traceless diagonal matrices in different MUBs bounds the fourth moment
of all tangent projections at once \cite{wu}. Conversely, averaging those projections
over a tangent sphere gives a direction in which the interference is large.

For $20\le m\le23$, let $\eta_*$ be the largest angular radius on which
every intended probability is at least $0.9$ for the specified $256m$ keys.
Keep $\rho=\sqrt{128}$ and $A=\sqrt2$. For $c=\cos\eta$, $t=\rho\sin\eta$,
$0\le\eta<\pi/2$, write
\[
 W_c(\theta)=\tfrac12[\cosh(cA\cos\theta)+\cosh(cA\sin\theta)],\quad
 X(c)=256\sum_{a=1}^{m-1} W_c(\theta_a),\quad E=e^{\rho c}.
\]
Define $C=254+1/E+X(c)$, $D=1+(m-1)/64$ and
\[
 J=m+(\cosh A-1)\left[\tfrac m2(1+1/\sqrt2)-1\right].
\]
\begin{theorem}[Cap bracket for a fixed dictionary]\label{thm:cap-bracket}
Let $p_*(\eta)$ denote the minimum target probability over all records and
all probes in their closed caps. Set
\begin{align*}
 R_+&=Jt^2+2D\cosh A\,(\cosh t-1-t^2/2)
      +2\sqrt{(m-1)D}\sinh A\,(\sinh t-t),\\
 R_-&=\frac{t^2}{254}\left(254+\frac{63}{64}X(c)\right).
\end{align*}
Then
\[
 \frac{E}{E+C+R_+}\ \le\ p_*(\eta)\ \le\ \frac{E}{E+C+R_-}.
\]
In particular $0.09088\le\eta_*<0.09244$ radians for $5{,}632$ keys.
\end{theorem}
\begin{proof}
Fix a target $u$ and take a unit real tangent $v\perp u$. In each group choose
the $128$ orthonormal representatives of its antipodal pairs. For representative
$k_j$ put $a_j=\rho c\langle u,k_j\rangle$ and $z_j=\langle v,k_j\rangle$
using real inner products. The target pair has $z_j=0$. Relative to the radial
probe $cu$, the off-target exponential sum at $cu+v\sin\eta$ changes by
\[
 2\sum_j\cosh(a_j)[\cosh(tz_j)-1]
 +2\sum_j\sinh(a_j)[\sinh(tz_j)-tz_j].
\]
Here the linear term vanishes by Theorem~\ref{thm:robust}. The radial sum is
exactly $C$, since every record has one antipode, 254 orthogonal neighbors
in its group, and the full four-phase sums in the other groups.

To estimate the fourth moment identify $v$ with a complex unit vector.
For a complex basis $f_1,\ldots,f_{64}$ the orthogonal projection of
$vv^*-I/64$ onto the traceless Hermitian matrices diagonal in this basis has
squared Frobenius norm $\sum_\ell|f_\ell^*v|^4-1/64$.
These diagonal subspaces are pairwise orthogonal, since the inner product of
two centered rank-one projectors from distinct bases is
$|f_\ell^*g_k|^2-1/64=0$. The sum of the squared projection norms is at
most $\|vv^*-I/64\|_F^2=1-1/64$. For each complex coordinate, the fourth
powers of its real and imaginary parts sum to at most its fourth power in
modulus. Thus $\sum_j z_j^4\le D$. The sum of $z_j^2$ outside the target
group is $m-1$. Cauchy--Schwarz bounds the corresponding sum of
$|z_j|^3$ by $\sqrt{(m-1)D}$.

For the quadratic term, the target group contributes exactly one to
$\sum_j\cosh(a_j)z_j^2$. In each other group of relative angle $\theta$
the contribution is at most
$1+(\cosh A-1)(1+|\cos(2\theta)|)/2$.
Indeed the squared projections sum to one and
$\cosh(Ax)\le1+(\cosh A-1)x^2$ for $|x|\le1$ by the power series.
Over all $m$ angles the squared cosines of twice the angle sum to $m/2$,
so the sum of absolute cosines is at most $m/\sqrt2$. Removing angle zero
gives the bound $J$. In the even remainder every power of $z_j$ is bounded
by $z_j^4$. In the odd remainder it is bounded in magnitude by $|z_j|^3$
and only groups outside the target group contribute. Using $|a_j|\le A$
there proves the upper interference bound. It holds throughout the cap
after division by $E$, because $R_+/E$ and each term of $C/E$ increase
weakly with angle.

For the converse choose $v$ uniformly on the unit sphere of the
127-dimensional real tangent space. The odd terms average to zero,
and $\mathbb E z_j^2=(1-\langle u,k_j\rangle^2)/127$.
Every squared cross-group overlap is at most $1/64$. Keeping only
the nonnegative quadratic term from the even part gives a mean
off-target sum at least $C+R_-$. Some direction attains at least
this sum, proving the other inequality.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Certified angular bracket in radians for each fixed four-phase
dictionary. At the lower angle every record succeeds in every direction.
At the upper angle some direction fails. The interval width is below
$2.3\%$ of the lower endpoint in every row. This is not a converse over
all possible dictionaries.}\label{tab:cap-bracket}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
Keys & Lower angle & Upper angle & Lower bound at left & Upper bound at right\\
\midrule
5,120 & .15606 & .15955 & .9000012375 & .8999997452\\
5,376 & .12706 & .12957 & .9000006998 & .8999994374\\
5,632 & .09088 & .09244 & .9000006042 & .8999990692\\
5,888 & .02583 & .02618 & .9000000419 & .8999998014\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Certificate arithmetic.}
We use rational enclosures.
The circular mean in Appendix~\ref{app:mub} at amplitude $cA$ uses
$\sum_{j=0}^{23}c^{2j}/(2^j(j!)^2)$ with the same remainder bound
$2^{25}/48!$. Subtract $W_c(0)$ from $m$ times the mean and multiply by
256 to enclose $X(c)$. The lower probability bound uses a lower cosine
in the whole ratio $C/E$, using monotonicity. For the upper probability
bound we use an upper $E$, lower $X(c)$ and lower $t$.
Alternating Taylor sums bracket sine and cosine. The exponential uses
100 terms with a geometric bound on the remaining positive tail.

%% file: partial128.tex
\subsection{An optimal extension of 23 complete groups}\label{sec:partial128}

Fix the $m=23$ complete four-phase groups in $\mathbb R^{128}$ from
Theorem~\ref{thm:robust}, at angles $\theta_a=\pi a/46$, $0\le a<23$.
There are $n=256m=5{,}888$ keys. An extension can add lines from any
of the remaining complex bases of Appendix~\ref{app:mub}. Each new
line can be rotated independently and can supply any subset of its
four phases, once each. Only the original keys are fixed. All column
weights and all unit-ball probes can change.

\begin{theorem}[Sharp extension count]\label{thm:partial128}
At $\rho=\sqrt{128}$ and target $0.9$, the largest extension adds
exactly 22 records. In particular $N(128,\sqrt{128},.9)\ge5{,}910$.
The converse below concerns this extension problem only.
\end{theorem}

\begin{proof}
Put $A=\sqrt2$, $E=e^\rho$, $B=E/9$, $h=\cosh A-1$ and
$M=W(0)=1+h/2$, with $W$ as in Theorem~\ref{thm:robust}.
For each row, achieving the target is equivalent to
\[
 C_i(x,w)=\sum_{j\ne i}\frac{w_j}{w_i}
             e^{\rho+\rho x_i^\top(k_j-k_i)}\le B .
\]
We use $3/2\le W(t)\le M$, by the power series and
$\cos^{2j}t+\sin^{2j}t\le1$ for $j\ge1$. Define
\[
 U(t)=\frac1m\sum_{a=0}^{m-1} W(\theta_a-t),\qquad
 C_0=nU(0)-256(M-1)-2+E^{-1}.
\]
Thus $C_0$ is the original equal-weight cost at a matching probe.
The circular average for $U(t)$ uses 92 equally spaced angles. By the
moment argument of Appendix~\ref{app:mub}, uniformly in $t$,
\[
 U_-\le U(t)\le U_+,\qquad
 U_-=\sum_{j=0}^{23}\frac1{2^j(j!)^2},\qquad
 U_+=U_-+\frac{2^{25}}{48!}.
\]

\emph{Construction.}
Use matching probes. In an unrotated 24th basis, take all four phases
on five lines and just $v,-v$ on a sixth. Give each new row weight
$w_*=1.0152$. For each original row $i$ in group $a$ set
\[
 L=B+2-E^{-1},\qquad
 D_i=2\cosh(\rho k_i^\top v)-2W(\theta_a),\qquad
 w_i=1+\frac{w_*D_i}{L}.
\]
Within each four-phase line $D_i$ takes each sign of
$d(\theta_a)=\cosh(A\cos\theta_a)-\cosh(A\sin\theta_a)$ twice,
with the same value on antipodes. Indeed the unrotated complex overlaps
are fourth roots of unity divided by eight. In particular each group
still has mass 256 and $|w_i-1|\le w_*h/L<0.000132$.

At a probe in group $a$, changing the weights in a different original
group $b$ changes the unnormalized interference by at most
$128w_*|d(\theta_b)d(\theta_b-\theta_a)|/L$.
Each of its 64 lines has one antipodal pair with positive correction
and one with negative correction, and the difference of pair scores is
$\pm 2d(\theta_b-\theta_a)$. The same estimate applies to any new probe
by using angle zero. For $x,y\ge0$, $x+y=1$, we have
$|x^j-y^j|\le|x-y|$ for $j\ge1$ by factoring the difference.
The series therefore gives $|d(t)|\le h|\cos(2t)|$.
Since $\sum_b\cos^2(2\theta_b-2t)=m/2$ for every $t$, Cauchy--Schwarz
bounds the total absolute change from these groups by
\[
 P=\frac{128w_*h^2m}{2L}<0.228 .
\]
Within its own group an original row has interference
$256-(2-E^{-1})w_i$. The added rows contribute
$w_*[22W(\theta_a)+D_i]$. The choice of $L$ cancels the $D_i$ term
in the slack. Each added row has one antipode and 20 orthogonal
neighbors among the additions. Thus
\begin{align*}
 w_i[B-C_i(k,w)]&\ge B-C_0-22w_*M-P>0.126
       &&\text{on original rows},\\
 w_i[B-C_i(k,w)]&\ge w_*(B-20-E^{-1})-nU_+-P>0.889
       &&\text{on added rows}.
\end{align*}
The certified minimum probability is at least $0.900001230899$.

\emph{Converse.}
By deletion it suffices to rule out $b=23$ additions. In the sum of
the $C_i$ discard every interaction between two additions, writing
$j\sim i$ for the remaining off-diagonal pairs. Put
$t_{ij}=\rho k_i^\top k_j$ and
\[
 J_i=\sum_{j\sim i}e^{t_{ij}}(k_j-k_i)=-r_i k_i+\xi_i,\qquad
 \xi_i\perp k_i .
\]
Pair opposite directed terms by AM--GM to cancel the weights. Their
geometric mean is $e^{t_{ij}}$ times the exponential of
$\rho[(x_i-k_i)^\top(k_j-k_i)+(x_j-k_j)^\top(k_i-k_j)]/2$.
Using $e^z\ge1+z$, and summing both directions, gives
\[
 \sum_i C_i(x,w)\ge nC_0+2nbU_-+\rho\sum_i(x_i-k_i)^\top J_i .
\]
Here each added row of angle $t$ has interaction $nU(t)$ with the
original rows. Every row sees at least 22 complete other groups with
$k_i^\top k_j\le1/8$. Hence
$r_i\ge R=22\cdot256\cdot(7/8)(3/2)=7392$. Because $\|x_i\|\le1$,
\[
 (x_i-k_i)^\top J_i\ge r_i-\sqrt{r_i^2+\|\xi_i\|^2}
                   \ge-\|\xi_i\|^2/(2R).
\]

For each original row the other original rows have zero tangential
sum by Theorem~\ref{thm:robust}. The Gram matrix of the additions has
absolute row sums at most $G=2+(b-1)/8$, allowing one antipode,
orthogonal phases on the same line, and overlap at most $1/8$ on
other lines. Its operator norm is at most $G$. Projecting the weighted
sum of the additions onto the tangent space thus gives
$\|\xi_i\|^2\le G\sum_{j\ {\rm added}}e^{2t_{ij}}$.
For each addition the mean of $e^{2t_{ij}}$ over each original group
is bounded by $(1+\cosh(2A))/2=\cosh^2 A<5$, using the same series
argument as for $W$. The original rows therefore contribute at most
$5nGb$ to the sum of squared tangent norms.

At an added row $u$ of angle $t$, the rephasing argument of
Theorem~\ref{thm:robust} puts each original group's gradient in the
real span of $u$ and $\mathrm i u$. Differentiating its score sum
$256W(\theta_a-t)$ along the phase circle bounds the group's
tangential contribution to $J_i$ by $256|W'(\theta_a-t)|/\rho$.
For $f(x)=\cosh(A\sqrt{x})$ on $[0,1]$ the power series gives
$1\le f'(x)\le\sinh(A)/A$. Thus
$|W'|\le(\sinh(A)/A-1)/2<1/5$ and $\|\xi_i\|\le n/(5\rho)$.
Combining these bounds yields
\[
 \frac{\sum_i C_i(x,w)}{n+b}\ge
 \frac{nC_0+2nbU_-}{n+b}
 -\frac{\rho}{2R(n+b)}\left(5nGb+\frac{bn^2}{25\rho^2}\right)
 >B+0.180 .
\]
Consequently some row has probability at most $0.899998220036$.
We verified all numerical inequalities
with outward rational enclosures, using the exponential and square-root
bounds of Appendix~\ref{app:mub}. An FP64 evaluation on the
constructed 5,910 rows gives minimum probability $0.9000035011$.
\end{proof}

%% file: pairs.tex
\subsection{An exact bound without a prescribed core}\label{sec:paired}

The next result frees every basis and its rotation but limits how many signs can be missing. The proof must control how much an independently chosen probe can gain by tilting toward missing directions.

\begin{theorem}[Arbitrary subsets of phase pairs]\label{thm:pairs}
In $\mathbb C^{64}$ choose any family of mutually unbiased bases whose cross inner products are fourth roots of unity divided by eight. Rotate each basis by an arbitrary common phase. On each complex line keep either, both or neither of the pairs $\{\pm u\},\{\pm iu\}$ from the rotated basis. Optionally add one unpaired sign on an unused real axis of a rotated basis. Realify in dimension 128. At $\rho=\sqrt{128}$ and $\tau=.9$, the maximum size in this class is exactly $5{,}910$, even with arbitrary positive masses and independent probes of norm at most one.
\end{theorem}
\begin{proof}
The construction in Theorem~\ref{thm:partial128} has this form. First assume every sign has its antipode. A larger example could be reduced to $n=5{,}912$ by deleting pairs. We rule this out. Regard the keys as complex vectors with real inner product $\Re(x^*y)$. Write $\theta_g,n_g$ for the angle and size of group $g$. There are at most 65 groups, by orthogonality of their 63-dimensional traceless real diagonal subspaces in the space of traceless Hermitian matrices. Define
\[
 S_g=\sum_{j\in g}k_j k_j^*,\qquad H_g=S_g-(n_g/64)I,\qquad
 T_g=\sum_{j\in g}k_j k_j^\top .
\]
The $H_g$ are pairwise orthogonal in the Frobenius inner product. A line contributing one pair gives eigenvalue 2 in $S_g$ and a coefficient of modulus 2 in $T_g$. Two pairs give 4 and 0. Thus
\begin{align}
 \|H_g\|_F^2+\|T_g\|_F^2 &=4n_g-n_g^2/64,\label{eq:pairs_frame}\\
 \left\|\sum_g S_g\right\|_{\rm op}
 &\le n/64+\sqrt{4n-n^2/(64\cdot65)}<216.\label{eq:pairs_op}
\end{align}
For the second inequality, bound the norm of the traceless sum by its Frobenius norm and use Cauchy--Schwarz on the group sizes.

\emph{Fourier expansion.} Let $A=\sqrt2$, $a_m=\sum_{r\ge0}2^{-r-|m|/2}/[r!(r+|m|)!]$. Multiplication of the two exponential series gives $e^{A\cos u}=\sum_{m\in\mathbb Z}a_m e^{imu}$. For a cross-group pair $x\in g,y\in h$ put $z=8x^*y$ and $\delta=\theta_h-\theta_g$. Then $|z|=1$, $z^4=e^{4i\delta}$ and $t=\rho\Re(x^*y)=A\Re z$. Separating residues modulo four gives
\[
 \cosh t=W(\delta)+z^2\sum_{\ell}a_{4\ell+2}e^{4i\ell\delta},
 \qquad
 \sinh t=2\Re\left(z\sum_\ell a_{4\ell+1}e^{4i\ell\delta}\right),
 \qquad W(\delta)=\sum_\ell a_{4\ell}e^{4i\ell\delta}.
\]
Here and below the Fourier indices range over all integers. Put $v=W(0)-1=\sum_\ell a_{4\ell+2}$, and for $D=N,H,T$ use the notation $D_\ell'=\sum_g e^{4i\ell\theta_g}D_g$ with $N_g=n_g$.

\emph{Exact slack at tied probes.} Use the costs $C_i$ defined in Theorem~\ref{thm:partial128}. Summing the even part suffices between groups by antipodal symmetry. The within-group contribution is $n_g(n_g-2+e^{-\rho})$. The cross term from $z^2$ sums by $\sum_{x\in g,y\in h}(x^*y)^2=\operatorname{tr}(T_g^*T_h)$. Add and subtract the equal-group terms of the Fourier sums and apply \eqref{eq:pairs_frame}. This yields
\begin{align*}
 \sum_i C_i(k,\mathbf1)&=n\big(na_0-256v-2+e^{-\rho}\big)+Z_N+Z_H+Z_T,\\
 Z_N&=\sum_{\ell\ne0}a_{4\ell}|N_\ell'|^2,\qquad
 Z_H=64v\sum_g\|H_g\|_F^2,\qquad
 Z_T=64\sum_\ell a_{4\ell+2}\|T_\ell'\|_F^2 .
\end{align*}
Indeed the subtractions beyond the within-group term are $v\sum_g(n_g^2+64\|T_g\|_F^2)=256vn-Z_H$. Each surplus is nonnegative.

\emph{Cost of freely moving the probes.}
Write $Z=Z_N+Z_H+Z_T$. Form $J_i=-r_i k_i+\xi_i$ as in Theorem~\ref{thm:partial128}, now including all off-diagonal pairs. A cross-group pair of opposite signs contributes $2(\cosh t-(t/\rho)\sinh t)\ge 2$ to $r_i$. Indeed the expression in parentheses is even and increasing for $0\le t\le\sqrt2$ since $t\coth t\le 1+t<\rho-1$. Thus $r_i\ge n-256=5656$. The same AM--GM and tangent estimate gives
\[
 \sum_i C_i(x,w)\ \ge\ n(na_0-256v-2+e^{-\rho})+Z
 -\frac{\rho}{2\cdot5656}\sum_i\|\xi_i\|^2 .
\]

To control the final term, take $x=k_i$ in group $g$ and let $\mathcal P_x$ denote real projection onto $x^\perp$. A cross-group contribution to the tangent sum uses the odd part because the sign of $y$ also changes. With $C(\delta)=\sum_\ell a_{4\ell+1}e^{4i\ell\delta}$ it equals
\[
 \mathcal P_x \sum_{y\in h} y\sinh t
 =8\mathcal P_x\left(\overline{C(\delta)}S_h x+C(\delta)T_h\overline x\right).
\]
For $h=g$ the right side projects to zero since both vectors are real multiples of $x$, as is the true within-group sum. We may therefore sum over all $h$.

Split the tangent field into the scalar part of $S_h$, its traceless part, and the $T_h$ part. Denote their norms over all rows (square root of summed squares) by $b_N,b_H,b_T$. Since $2e^{i\delta}C(\delta)=\sinh(A\cos\delta)+i\sinh(A\sin\delta)$, we have $W'(\delta) =A\Im C(\delta)$. The scalar part at $x$ has magnitude $|\sum_h n_h W'(\theta_h-\theta_g)|/\rho$. Cauchy--Schwarz in the Fourier sum gives
\[
 b_N^2\le n[-W''(0)] Z_N/\rho^2 < 18 Z_N
 \quad\text{when }Z_N>0 .
\]
The non-strict bound holds also at zero. In fact $-W''(0)=(A\sinh A-2)/2$. By \eqref{eq:pairs_op}, $\sum_i\|Dk_i\|^2\le216\|D\|_F^2$ for any complex matrix $D$, also with conjugate inputs. Moreover $\|H_\ell'\|_F^2=\sum_g\|H_g\|_F^2$ by orthogonality. The unprojected $T$ field is $8\sum_\ell a_{4\ell+1}e^{-4i\ell\theta_g}T_\ell^\prime\overline{x}$. Applying the triangle inequality to the Fourier modes, then weighted Cauchy--Schwarz for $T$, gives
\[
 b_H^2\le\frac{216}{v}\Big(\sum_\ell a_{4\ell+1}\Big)^2 Z_H\le345Z_H,\qquad
 b_T^2\le216\sum_\ell\frac{a_{4\ell+1}^2}{a_{4\ell+2}} Z_T\le610Z_T .
\]
Consequently $\sum_i\|\xi_i\|^2\le (b_N+b_H+b_T)^2\le973 Z$. As $973\rho<2\cdot5656$, the moving probes cannot erase the full surplus. Finally $na_0-256v-2+e^{-\rho}>e^\rho/9+1.73$, which contradicts feasibility.

For clarity, $\sum_\ell a_{4\ell+1}=\sinh(A)/2$. In the ratio series the indices $\ell=0,-1$ contribute $(a_1^2+a_3^2)/a_2$. For $m=|4\ell+1|\ge5$ the defining series bounds the individual ratio above by
$2^{-(m-1)/2}(m+1)e^{1/(m+1)}/m!$, using just the first denominator term. The bound sums to less than $.021$ even over all integers $m\ge5$. The complete ratio sum is below $2.82$.

\emph{One unmatched sign.}
If precisely one sign is unmatched, deletion reduces the problem to $n=5{,}911$. The right side of \eqref{eq:pairs_frame} decreases by 2 in that group. The within-group cost increases by $1-e^{-\rho}$ relative to the formula above, and the odd terms between groups still sum to zero. Thus the tied cost gains $128v+1-e^{-\rho}>0$. For each row outside the exceptional group, the lone key $y$ adds $\mathcal P_x y\cosh t$ to the tangent formula. Within the group, it contributes at most one in norm at an orthogonal key. The new field has norm at most $Q=\sqrt{5911}\cosh A$. We may take $r_i\ge5654$ and $h=\rho/(2\cdot5654)$. Using the sharper constants $18+344+601<965$ verified by rational bounds, the change after allowing arbitrary probes satisfies
\[
 Z-h(\sqrt{965Z}+Q)^2\ \ge\ -hQ^2/(1-965h)>-814.
\]
The tied base term exceeds $n e^\rho/9$ by more than 1,020. This rules out the last case.
\end{proof}

%% file: partial256.tex
\begin{theorem}[Signed real bases]\label{thm:partial256}
In $d=256$ at $\rho=16$ and $\tau=.99$, the maximum over subsets of signed real mutually unbiased bases is \textbf{58,349}, even allowing arbitrary positive column masses and separate probes in the unit ball. This restriction is on the keys. An unrestricted upper certificate is given separately.
\end{theorem}
\begin{proof}

Write $c=\cosh(1)$, $s=\sinh(1)$ and $T=e^{16}/99$. A row succeeds precisely when
\[
 C_i(x,w)=\sum_{j\ne i}(w_j/w_i)\exp\{16+16x_i^\top(k_j-k_i)\}\le T.
\]
Use tied probes, 113 complete signed bases of mass one per key, then 246 pairs and a single sign on a further line in a 114th basis, each of its 493 keys of mass $w=8193/8192$. Each complete pair in another basis contributes $2c$ before weighting. On complete and partial rows respectively, the costs are at most
\begin{align*}
 510+e^{-16}+112\cdot512c+w(492c+e)&\le 89758.422885,\\
 492+113\cdot512c/w&\le 89757.576532 .
\end{align*}
Both are below $T\in[89758.692126,89758.692127]$, giving probability at least $.990000029696$.

For the converse take $n=58{,}350$, deleting any excess keys. A real family has at most 129 bases because their $(d-1)$-dimensional traceless diagonal subspaces are mutually orthogonal inside the $d(d+1)/2-1$ dimensional space of traceless symmetric matrices. Write $u$ for the number of unpaired keys, $W_g$ for the sum of keys in group $g$, $W=\sum_g W_g$, $S=\sum_i k_i k_i^\top$ and $H=S-(n/d)I$. Then $u=\sum_g\|W_g\|^2\le129\cdot512-n$, since each unpaired key requires a missing sign, and $S\preceq258I$.

Put $A=c-1$, $B=16s$, $D=1+256A-B-e^{-16}>0$, and $t_{ij}=16k_i^\top k_j$. At $t=0,\pm1$ the polynomial $Q(t)=1+st+At^2$ equals $e^t$. At each antipode it overestimates by $D$. Since $\sum_{ij}t_{ij}=16\|W\|^2$ and $\sum_{ij}t_{ij}^2=256\operatorname{tr}(S^2)$, removing $n$ diagonals and correcting $n-u$ ordered antipodes gives
\[
 \sum_i C_i(k,\mathbf1)=nC_0+Z,\qquad
 C_0=n-2+(n-512)A+e^{-16},\qquad
 Z=B\|W\|^2+256A\|H\|_F^2+Du.
\]
We show that moving probes and changing masses can save at most $.840Z$. Pair opposite entries by AM--GM to cancel the masses, then use $e^z\ge1+z$ on the changes from $t_{ij}$. This gives
\[
 \sum_i C_i(x,w)\ge nC_0+Z+16\sum_i(x_i-k_i)^\top J_i,\qquad
 J_i=\sum_{j\ne i}e^{t_{ij}}(k_j-k_i).
\]
Write $J_i=-r_i k_i+\xi_i$ with $\xi_i\perp k_i$. Each cross-group term in $r_i$ is $c-s/16\pm(s-c/16)$, with signs canceling in pairs. Same-group terms are nonnegative. Thus
\[
 r_i\ge R=(n-512)(c-s/16)-(129\cdot512-n)(s-c/16)>76696.
\]
For $i$ in group $g$, $\xi_i$ is the orthogonal projection of $cW-AW_g+BHk_i$ onto $k_i^\perp$. Indeed $e^t=c+st$ across groups, and within group $g$ the only deviations from unit weights occur parallel to $k_i$. Weighted Cauchy--Schwarz, $\sum_i\|Hk_i\|^2=\operatorname{tr}(H^2S)$ and the group size bound yield
\[
 \sum_i\|\xi_i\|^2\le KZ,\qquad
 K=\frac{nc^2}{B}+\frac{512A^2}{D}+\frac{258B^2}{256A}.
\]
Finally $(x_i-k_i)^\top J_i\ge r_i-\|J_i\|\ge-\|\xi_i\|^2/(2R)$. Since $8K/R<.840$, the average cost is at least $C_0\ge89758.697756>T$. Rational enclosures verify the strict inequalities. The centered 58,348-key benchmark bank is unchanged.

\end{proof}

%% file: occupancy.tex
\subsection{A uniform law for partially filled real bases}\label{sec:occupancy}

The arithmetic of the last incomplete basis is visible even as the dimension grows. It contributes a bounded correction to a cost of order $d^2$. That correction can affect the final integer count. We can resolve it up to a vanishing \emph{additive} error while allowing all masses and probes to change.

\begin{theorem}[Sharp occupancy correction]\label{thm:occupancy}
Fix $\alpha>0$. Consider any available family of real mutually unbiased bases in dimension $d$ large enough to supply $n\ge\alpha d^2$ distinct signed keys. Let $\rho=\sqrt d$, $c=\cosh 1$, $s=\sinh 1$, $A=c-1$, $r=n\bmod 2d$. Minimize the maximum cost
\[
 \mathcal C_{d,n}=\min_{k,x,w}\max_i
 \sum_{j\ne i}(w_j/w_i)\exp\{\rho+\rho x_i^\top(k_j-k_i)\}
\]
over all such $n$-key subsets, positive weights and unit-ball probes. Put $C_0=n-2+(n-2d)A+e^{-\rho}$. Uniformly over those families and counts, as $d\to\infty$,
\[
 \mathcal C_{d,n}=C_0+A\,r(2d-r)/n+O_\alpha(d^{-1/2}).
\]
For all sufficiently large $d$ the answer is exactly $C_0$ if $r=0$. In general the best worst-row probability is $e^\rho/(e^\rho+\mathcal C_{d,n})$.
\end{theorem}
\begin{proof}
Use the real-basis proof above, replacing $16,256,512$ by $\rho,d,2d$. Write $n_g$ for the selected group sizes, $u$ for the number of unpaired keys, $B=\rho s$, $D=1+dA-B-e^{-\rho}$, and $L=\sum_g n_g(2d-n_g)$. The same symbols $W,W_g,S,H,J_i,r_i,\xi_i$ denote the corresponding sums, matrices and projected forces of Theorem~\ref{thm:partial256}. Orthogonal traceless diagonal subspaces give $d\|H\|_F^2=L-du$. In particular $u\le L/d$. The exact tied cost summed over all rows is
\[
 nC_0+Z_W+Z_0,\qquad
 Z_W=B\|W\|^2,\qquad Z_0=dA\|H\|_F^2+Du=AL+(1-B-e^{-\rho})u.
\]
We have $Z_0\ge(A-O(d^{-1/2}))L$. The moving-probe penalty is bounded by $\frac{\rho}{2}\sum_i\|\xi_i\|^2/r_i$, where $r_i$ denotes a radial force, distinct from the remainder $r$.

\emph{Averaging the radial factors.}
Each $r_i$ is bounded below by $(n-2d)e^{-1}(1-1/\rho)$ from cross-group terms alone. For $i$ in group $g$, those terms sum to
\[
 (n-n_g)(c-s/\rho)+(s-c/\rho)\rho\, k_i^\top(W-W_g).
\]
The other terms are $O(d)$. The real basis count is at most $d/2+1$, so $S\preceq(d+2)I$ and $\|W\|^2\le(d/2+1)u$. Hence $n^{-1}\sum_i|k_i^\top W|\le\sqrt{(d+2)\|W\|^2/n}=O(d)$, while $|k_i^\top W_g|\le1$. It follows that $n^{-1}\sum_i |r_i-nc|=O_\alpha(n/\sqrt d)$. Using the uniform lower bound on each denominator,
\[
 \sum_i 1/r_i=1/c+O_\alpha(d^{-1/2}).
\]

Projecting $cW$ alone thus costs at most $(c/(2s)+O_\alpha(d^{-1/2}))Z_W$. Since $c/(2s)<.66$, the factor stays strictly below one. For the remaining vector $-AW_g+BHk_i$ before projection, the squared lengths sum to at most
\[
 4dA^2u+2B^2(d+2)\|H\|_F^2=O(d)Z_0.
\]
Its weighted penalty is $O_\alpha(d^{-1/2})Z_0$. Combining the two fields by $\|a+b\|^2\le(5/4)\|a\|^2+5\|b\|^2$ leaves a nonnegative coefficient on $Z_W$ for all sufficiently large $d$. Thus the maximum cost is at least $C_0+(A-O_\alpha(d^{-1/2}))L/n$. Filling bases in order maximizes $\sum n_g^2$ under $0\le n_g\le2d$, so $L\ge r(2d-r)$. The latter quantity is at most $d^2$. This proves the lower bound including the exact inequality at $r=0$.

\emph{Reweighting the last basis.}
Take $b=\lfloor n/(2d)\rfloor$ full signed bases and $r$ more keys from the next basis in pairs with at most one singleton $y$. If $r=0$, equal weights at matching probes give $C_0$. Otherwise let $M_{ij}=e^{\rho k_i^\top k_j}$ off the diagonal and zero on it. Write $p=M\mathbf1$ and $z_i=\mathbf1_{\{k_i=y\}}$, with all singleton-dependent terms zero when $r$ is even. Let $\sigma_i=\rho k_i^\top y$ on full groups if the singleton exists, and zero elsewhere. Direct counting yields
\[
 p_i=C_0+A(2d-r)\mathbf1_{\{i\ {\rm partial}\}}
       +(1-e^{-\rho})z_i+s\sigma_i .
\]
Choose $w_i=p_i+4z_i$. Then
\[
 (Mw)_i-C_0w_i
 =A(2d-r)\sum_{j\ {\rm partial}}M_{ij}
 +(5-e^{-\rho})(Mz)_i+s(M\sigma)_i-4C_0z_i .
\]
The sum over the partial group is at most $rc+s$, and $(Mz)_i\le e$. On a full row, each other complete group contributes $2ds\,k_i^\top y$ to $(M\sigma)_i$ by the tight-frame identity, and the own group contributes $O(1)$. Thus $(M\sigma)_i=O(d^{3/2})$ there. On a partial row the total is $2dbs\,k_i^\top y$. This is zero except on the singleton, where $2dbs^2\le ns^2<4C_0$ for large $d$. Finally $w_i=nc+O(d)$ uniformly. Dividing the preceding display by $w_i$ gives the matching upper bound. Positivity is immediate, and a minimizing positive weight vector exists by the Perron characterization for each fixed choice of keys and probes, followed by compactness.
\end{proof}
We checked the construction using high-precision row sums and a separate explicit-matrix test. For $d=256,n=58{,}349$ the construction has maximum cost $89{,}757.298$ to three decimals, compared with the leading prediction $89{,}757.242$. This is a test of the displayed construction, not an exact computation of its optimum. For $n=d^2/2+d+1$, the absolute difference decreases from $.1440$ at $d=64$ to $.00354$ or less at $d=65{,}536$.

For example, if $n$ is a whole number of signed bases and $n\ge\alpha d^2$, the target $e^\rho/(e^\rho+C_0)$ separates exactly $n$ from $n+1$ for sufficiently large $d$ in the family. The base cost increases by $c$ at the next integer and the correction is nonnegative up to a vanishing error. This is a near-unit probability regime for polynomially many positions. It complements the fixed-probability, exponentially large regime of Theorem~\ref{thm:cap}.

%% file: tilt.tex
\subsection{The correction for moving the probes}\label{sec:tilt}

The first occupancy correction depends only on the number of keys in the
last group. At the next order the signs matter. In particular, a half-filled
group can use one sign on each axis. A common component of these keys
makes it advantageous to move the probes slightly.

\begin{theorem}[Second-order occupancy law]\label{thm:tilt}
Under the hypotheses and notation of Theorem~\ref{thm:occupancy}, put
$L_*=r(2d-r)$ and $m=\min(r,2d-r)$. Uniformly over the allowed families
and counts,
\begin{equation}\label{eq:tilt}
 \mathcal C_{d,n}
 = C_0+\frac{A L_*}{n}
 -\frac{\sqrt d}{2cn}\left(s^2\frac{L_*}{d}+m\right)
 +O_\alpha(d^{-1}).
\end{equation}
To attain this expansion, fill $b=\lfloor n/(2d)\rfloor$ complete signed
bases and use as many unpaired signs as possible in the last group.
For the resulting keys take
\[
 x_i=\frac{k_i-\xi_i/(nc)}{\|k_i-\xi_i/(nc)\|}
\]
and use positive Perron weights for the off-diagonal cost matrix.
\end{theorem}

\begin{proof}
Here $n=\Theta_\alpha(d^2)$ by the basis count bound. All order constants
below may depend on $\alpha$. The case $r=0$ follows from
Theorem~\ref{thm:occupancy}. Suppose $r>0$.

\emph{Localization of a minimizing bank.}
Retain the strictly positive coefficient of $Z_W$ in the lower bound of
Theorem~\ref{thm:occupancy}, and use its upper bound. For a minimizer,
\[
 A L_*+O(d^{3/2})
 \ \ge\ n(\mathcal C_{d,n}-C_0)
 \ \ge\ (A-O(d^{-1/2}))L+\Omega(\sqrt d)\|W\|^2.
\]
First $L=O(d^2)$. Subtracting $AL_*$ and using $L\ge L_*$ then gives
\[
 \Delta=L-L_*=O(d^{3/2}),\qquad \|W\|^2=O(d),\qquad
 u\le L/d=O(d),\qquad \|H\|_F=O(\sqrt d).
\]
The radial formula now gives $r_i=nc+O(n/\sqrt d)$ uniformly.

\emph{A sharper estimate on the tangent field.}
The force $\xi_i$ is the projection of $cW+BHk_i-AW_{g(i)}$
orthogonal to $k_i$, where $g(i)$ indexes its group. Before projection
the mean squared norm is
\begin{equation}\label{eq:tilt-field}
 \frac1n\sum_i\|cW+BHk_i-AW_{g(i)}\|^2
 =c^2\|W\|^2+s^2(L/d-u)+O(\sqrt d).
\end{equation}
Indeed, $S=(n/d)I+H$ and $|\operatorname{tr}(H^3)|\le\|H\|_F^3$, so
\[
 \frac{B^2}{n}\operatorname{tr}(H^2S)
 =s^2\|H\|_F^2+O(\sqrt d),\qquad
 \frac{2cB}{n} W^\top HW=O(1).
\]
The mean square of the group term is at most $2dA^2u/n=O(1)$, giving
cross terms of order at most $\sqrt d$ by Cauchy--Schwarz. Projection
can only lower the mean square. Using \eqref{eq:tilt-field} in the penalty
$\frac{\rho}{2}\sum_i\|\xi_i\|^2/r_i$ costs $O(d)$ in the summed bound
from the errors in the field and radial estimates. Since $c^2-s^2=1$,
\begin{align}
 n(\mathcal C_{d,n}-C_0)
 &\ge AL-\frac{\sqrt d}{2c}\left(s^2 L/d+u\right)
 +\sqrt d(s-c/2)(\|W\|^2-u)-O(d).
 \label{eq:tilt-sum}
\end{align}

\emph{Controlling cancellations between groups.}
We may replace $(L,u,\|W\|^2)$ by $(L_*,m,m)$ on the right of
\eqref{eq:tilt-sum} at the expense of $O(d)$ in the lower bound.
The term $\Delta/\sqrt d$ is already $O(d)$. If $m\le K\sqrt d$
for a fixed large $K$, then $u\le L/d\le2m+\Delta/d=O_K(\sqrt d)$,
and the claim follows from $s-c/2>0$.

Otherwise sort group sizes in decreasing order. Let $h$ count empty
slots among the first $b$ groups and $t$ count keys strictly after group
$b+1$. The middle group $b+1$ has size $p=r+h-t$. Each earlier deficit
is at most $2d-p$, and each later size at most $p$. Bounding the sums
of their squares by $(2d-p)h$ and $pt$ respectively gives, with $k=h+t$,
\[
 \Delta=4d^2 b+r^2-\sum_g n_g^2
 \ \ge\ (2d-r)h+rt\ \ge\ mk .
\]
At most $k$ unpaired signs occur outside the middle group, and that
group has at most $\min(p,2d-p)\le m+k$. Thus $u\le m+2k$.
Write $W=W_{\rm mid}+W_{\rm out}$ for the corresponding sums.
Orthogonality within groups and unbiasedness across them give
\[
 \|W_{\rm mid}\|^2=u_{\rm mid}\le u\le2m+\Delta/d=O(m),\qquad
 \|W_{\rm out}\|^2\le k+k^2/\sqrt d .
\]
Consequently
\[
 \sqrt d\,(u-\|W\|^2)
 \le \sqrt d\,k+O\big(\sqrt{dmk}+d^{1/4}\sqrt m\,k\big).
\]
Both this upper bound and $2\sqrt d\,k$ are at most
$\delta\Delta+O_\delta(d)$ for any fixed $\delta>0$ by choosing $K$
large enough. Indeed $\sqrt d/m\le 1/K$, $d^{1/4}/\sqrt m\le1/\sqrt K$,
and $\sqrt{dmk}\le\delta' mk+d/(4\delta')$ for any $\delta'>0$.
Choosing $\delta$ small enough absorbs the losses into $A\Delta$.
This proves the replacement and hence the lower bound in \eqref{eq:tilt}.

\emph{The construction and probe displacement.}
For $r\le d$ use one sign on each of $r$ axes in the last group.
Otherwise use one sign on every axis and the opposite signs on $r-d$
axes. Then $L=L_*$, $u=\|W\|^2=m$, and
$H=S_{\rm partial}-(r/d)I$ has operator norm at most two, where
$S_{\rm partial}$ sums $k_jk_j^\top$ over the last group. In particular
$\|\xi_i\|=O(\sqrt d)$ uniformly. Projection in \eqref{eq:tilt-field}
removes only $O(1)$ in mean square. On complete groups
$k_i^\top H k_i=0$ by unbiasedness, $W_{g(i)}=0$, and
$\sum_i(k_i^\top W)^2/n=W^\top SW/n=O(1)$. The $O(d)$ partial rows
each lose at most $O(d)$. Hence
\[
 \frac1n\sum_i\|\xi_i\|^2=s^2 L_*/d+m+O(\sqrt d).
\]

For the stated probes set $\delta_i=x_i-k_i$,
$a_{ij}=\rho\delta_i^\top(k_j-k_i)$ and $P_{ij}=M_{ij}e^{a_{ij}}$,
where $M$ is the zero-diagonal matrix in Theorem~\ref{thm:occupancy}.
Here $P$ denotes a cost matrix. Normalization gives
$\|\delta_i\|=O(d^{-3/2})$ and $|\delta_i^\top k_i|=O(d^{-3})$.
Thus $\max_{ij}|a_{ij}|=O(d^{-1})$ and
\[
 \sum_j a_{ij}^2\le
 2d\big(\delta_i^\top S\delta_i+n(\delta_i^\top k_i)^2\big)=O(d^{-1}).
\]
Since $M_{ij}\le e$, expanding the exponential leaves a uniformly
$O(d^{-1})$ remainder per row. Writing $h_i=\|\xi_i\|^2/(nc)^2$,
the linear term, using $r_i=nc+O(n/\sqrt d)$, is
\[
 \rho\delta_i^\top J_i
 =\rho\left[r_i\big(1-(1+h_i)^{-1/2}\big)
 -\frac{\|\xi_i\|^2}{nc\sqrt{1+h_i}}\right]
 =-\frac{\rho\|\xi_i\|^2}{2nc}+O(d^{-1}).
\]
The mean row sum of $M$ equals
$C_0+AL_*/n+(1-e^{-\rho})m/n$. Averaging the expansion therefore gives
the right side of \eqref{eq:tilt} for the mean row sum of $P$.

\emph{From the mean to the worst row.}
Write $e_0=\mathbf 1/\sqrt n$ and $F=P-C_0e_0e_0^\top$. We claim
\[
 \|F\|_{\rm op}=O(d^{3/2}),\qquad
 \|Fe_0\|+\|F^\top e_0\|=O(\sqrt d).
\]
First $\|P-M\|_F^2=O(n/d)=O(d)$ by the squared increment bound.
Between groups $M_{ij}=c+B k_i^\top k_j$. Subtract these two terms
globally. The remaining block-diagonal error has operator norm $O(d)$,
since each block has size at most $2d$ and its local frame operator has
norm at most two. Now use $\|S\|_{\rm op}\le d+2$ and $C_0-nc=O(d)$.
For the second bound, $M$ is symmetric. Each partial row sum deviates
from $C_0$ by $O(d)$, while the complete rows have deviations
$B k_i^\top W$ with mean square $O(d)$. This proves both estimates.

The Perron root $\lambda$ of $P$ is $\Omega(n)$ by the minimum row
sum. Write its positive eigenvector as $e_0+v$ with $v\perp e_0$.
Projection of its equation onto the orthogonal complement gives
\[
 \|v\|\le\frac{\|Fe_0\|}{\lambda-\|F\|_{\rm op}}
 =O(\sqrt d/n),\qquad
 |\lambda-e_0^\top P e_0|=|e_0^\top Fv|=O(d^{-1}).
\]
Taking that eigenvector as the column masses makes every row cost
$\lambda$ and proves the upper bound.
\end{proof}

\paragraph{Separating probe motion and sign choice.}
With tied probes but free weights the optimum is
$C_0+AL_*/n+O_\alpha(d^{-1})$. Indeed, the same localization and
cancellation estimates apply with the probe penalty set to zero.
They bound the loss $\sqrt d\,s(u-\|W\|^2)$ by $A\Delta+O(d)$.
The upper argument uses $M$ itself in the Perron estimate.
If instead probes are free and every sign must have its opposite,
then for even $n$ formula~\eqref{eq:tilt} holds with the $m$ term omitted.
In the lower bound $u=W^\top W=0$ and $L\ge L_*$. In the upper bound
take $r/2$ pairs in the last group. Its frame operator still has norm at
most two, and the mean squared projected force becomes
$s^2L_*/d+O(\sqrt d)$. Thus at $r=d$, permitting unpaired signs saves
$d^{3/2}/(2cn)+O_\alpha(d^{-1})$ relative to the best paired bank.

\paragraph{Numerical check.}
For $d=4^j$ take $b=d/4$ complete groups and $r=d$. Use the binary
construction above with positive first coordinate on the last basis, so
$W=\sqrt d\,e_1$ and $H=0$. The complete rows split by
$g=k_i^\top W=\pm1$ and the last group forms a third class. In a
different basis the $d$ rows of sign $h$ sum to $hW$, hence
$(d+\rho gh)/2$ have logit $+1$ against $k_i$. The others have logit
$-1$. As the displacement is in the span of $k_i,W$, this determines
the tilted class sums as well. The positive eigenvector of the resulting
three-by-three matrix lifts to a positive eigenvector on the entire bank.

We evaluated these class sums at 60 decimal
digits. Let $\widehat C$ denote \eqref{eq:tilt} without its remainder.
Across $j=2,\ldots,8$, the scaled difference $d(\lambda-\widehat C)$
lies between $2.49$ and $2.58$. At $d=64$ the balanced cost falls from
$3188.597639$ to $3188.377474$ after tilting. A separate dense check
of all 2,112 rows agrees within $10^{-8}$. These calculations test the
construction and the size of the remainder. They do not compute the
finite-dimensional optimum.

%% file: radial.tex
\subsection{Why altering column biases alone cannot fix the rounded keys}\label{sec:bf}
At width 128 the 5,904-row dictionary in Table~\ref{tab:cert} has little slack. Rounding each coordinate to BF16 changes the lengths. Let $h_a=(x_a,y_a)$ denote the stored cosine and sine of the phase in group $a$, before the common factor $1/8$. The cosine numerators in units of $1/2048$, including the endpoint, are
\[
\begin{split}
&2048,2040,2032,2008,1976,1936,1896,1840,1776,1704,1624,1536,1448,\\
&1352,1248,1136,1024,904,784,660,532,400,268,134,0.
\end{split}
\]
The sine numerators are reversed. Use the first 24 pairs. All remaining coordinates follow from signs and quarter turns. Write $s_a=\|h_a\|^2$ and $m_a=61+(a\bmod 2)$ for $a=0,\ldots,23$.

\begin{proposition}[A precision-dependent separation]\label{prop:radial}
For these stored keys and identical stored probes, even the optimal positive column weights have minimum diagonal probability at most $0.89997850$. With unit renormalization on both sides, equal masses give at least $0.90003668$ at each matching probe and at least $0.90000167$ on the entire cap of radius $0.0022$ radians about each normalized key. These bounds concern exact softmax on specified data.
\end{proposition}
\begin{proof}
Let $\rho=\sqrt{128}$, $u=\sqrt2\,h_a^\top h_b$ and $v=\sqrt2\det(h_a,h_b)$ for $a\ne b$. Cross-group logits on each line are $\{\pm u,\pm v\}$. The off-diagonal Gaussian row sum at any key of group $a$ is
\[
 B_a=e^{-\rho s_a}(4m_a-2+e^{-\rho s_a})
 +\sum_{b\ne a}2m_b e^{-\rho(s_a+s_b)/2}(\cosh u+\cosh v).
\]
The weighted average $\sum m_a B_a/\sum m_a$ exceeds $0.11113766$. By \eqref{eq:amgm} with the all-ones vector the largest reciprocal diagonal is at least one plus that average. No norm constraint is used in this step.

For normalized vectors replace $u,v$ by $u/\sqrt{s_as_b},v/\sqrt{s_as_b}$, so $u^2+v^2=2$. The off-target exponential sum excluding the antipode is $W_a=4m_a-2+\sum_{b\ne a}2m_b(\cosh u+\cosh v)$. Consider its gradient with respect to the scaled probe $\rho k_i$ at a matching key. In group $b$, the signed orthogonal pairs give squared gradient norm $4m_b(\sinh^2u+\sinh^2v)$ and radial component $2m_b(u\sinh u+v\sinh v)/\rho$. Subtract the square of the latter before taking the square root. Summing the resulting tangential lengths gives a group-specific bound $L_a\le132.138$. The own-group orthogonal pairs have zero gradient.

A unit query at angle at most $\eta$ moves the scaled probe by at most $t=\rho\eta$. Its radial displacement is nonpositive and the radial derivative nonnegative. Apply the exponential remainder bound from Theorem~\ref{thm:robust} to the displacement. The orthogonal axes in each group are a subset of a basis, so Bessel's inequality suffices. For $E=\exp(\rho(1-\eta^2/2))$ the reciprocal probability is at most
\[
 1+E^{-1}\big[W_a+E^{-1}+tL_a+(2+46\cosh\sqrt2)(e^t-1-t)\big].
\]
We pair each $W_a$ with its own $L_a$ before minimizing the probability lower bound over groups. Only squared cross-group arguments are needed for $\cosh u$ and $u\sinh u$. The latter is bounded below by its first 23 nonzero terms. For $\cosh$ with squared argument at most 9 the tail from degree 48 is at most $2\cdot9^{24}/48!$.
\end{proof}

\begin{proposition}[A two-sided angular certificate]\label{prop:gradient}
In the normalized equal-mass dictionary, use character indices $b=0,\ldots,m_a-1$ in each group, with bit $j$ denoting the coefficient of $x^j$ in the polynomial basis of Appendix~\ref{app:mub}. Every unit query within $0.00557$ radians of its key assigns that record probability at least $0.900000057184$. Some unit query at angle $0.00564$ gives at most $0.899999957890$. Hence the largest common 90\% radius for these 5,904 keys lies in $[0.00557,0.00564)$ radians.
\end{proposition}
\begin{proof}
The certificate sums gradient vectors before taking norms. Quarter turns permute the dictionary, so it suffices to examine 1,476 representatives. Put $q_a=2048^2s_a$ and write each normalized key as $k_i=X_i/(8\sqrt{q_a})$ with integer $X_i$. Consider the gradient $G_i$ of the preceding off-target sum at $\rho k_i$. For each signed pair in group $b\ne a$, take one axis $X_j$ and set $d_{ij}=X_i^\top X_j/8$. Its contribution to $\sqrt{q_a/2}\,G_i$ is
\[
 X_j\frac{d_{ij}}{4q_b}
 \sum_{\ell\ge0}\frac{(2d_{ij}^2/(q_aq_b))^\ell}{(2\ell+1)!}.
\]
The series argument is at most two, so the tail after 20 terms is bounded by $2^{21}/41!$. We round each absolute coefficient down from its series lower bound in units of $10^{-12}$, restore the sign and verify the error is at most one such unit. We sum the integer products after checking an absolute overflow bound, then project onto $X_i^\perp$ using integer inner products. Orthogonal projection is contractive. The error in the resulting tangential norm is at most
\[
 10^{-12}(2952-2m_a)\sqrt{128\max_b q_b/q_a}.
\]
Including this allowance, the largest group bound $\ell_a$ on tangential norm is at most $32.961742730$.

Let $H_a$ be a nonnegative lower enclosure of the sum of radial components above and put $B'_a=2+2\sum_{b\ne a}\max(\cosh u,\cosh v)$. For actual angle $\alpha\le\eta$, set $\delta=1-\cos\alpha$ and $\Delta=\eta^2/2$. Retaining the negative radial term and using the largest paired weight in each group bounds the reciprocal probability by
\[
 1+e^{-2\rho(1-\delta)}+e^{-\rho(1-\delta)}(U_a-\rho \delta H_a),
 \qquad U_a=W_a+t\ell_a+B'_a(\exp(t)-1-t).
\]
Here $t=\rho\eta$. Use an upper enclosure for $U_a$. This enclosure exceeds $(1+\rho\Delta)H_a$, so the resulting upper bound increases on $[0,\Delta]$. With $\delta=\Delta$ and $\eta=0.00557$, group 14 gives the smallest certified probability.

For the converse use group 14, line 58, both indexed from zero. Let $h$ be the unit vector along the projected integer gradient just computed. Test $k_i\cos\alpha+h\sin\alpha$ at $\alpha=0.00564$. We bound sine by its cubic and quintic Taylor polynomials and cosine by its quadratic and quartic polynomials. Integer square roots give lower enclosures for the two terms of each competing logit on a $10^{-15}$ grid. The degree-19 Taylor polynomial of the exponential is a global lower bound. Summing it over 5,902 competitors, dropping the positive antipode contribution and bounding the target score from above proves the stated failure. Continuity gives failure also at some smaller angle.
\end{proof}

The gap between the two regimes is much larger than the variation in the FP32 implementation at a matching query. At the edge of a cap smaller changes can still flip a threshold decision. We therefore distinguish the exact inequalities from the finite-precision measurements in Section~\ref{sec:replica}.

%% file: sharper.tex
\subsection{Sharper unrestricted bounds and an integer obstruction}\label{sec:sharper}
The spherical reduction permits one-sided interpolation at the left endpoint. At width 256 this rules out 303 additional cardinalities at 99\%. At width 128 the polynomial bound at 90\% misses an integer by only $0.017821$. We exclude that integer using a quantitative obstruction to a spherical configuration having almost all its inner products close to two prescribed values.

\begin{theorem}\label{thm:sharper}
At $\rho=\sqrt d$, the unrestricted capacity lies in each corresponding interval in Table~\ref{tab:sharper}. In particular $N(128,\sqrt{128},.9)\le 6{,}118$ and $N(256,16,.99)\le58{,}453$.
\end{theorem}
\begin{table}[ht]
\centering\small
\caption{Bounds with independent unit-ball probes and arbitrary positive masses. Interpolation nodes are exact decimals. Only the 90\% row uses the additional integer argument.}\label{tab:sharper}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrlrr@{}}
\toprule
$d$ & $\tau$ & Simple node & Double nodes & Lower & Upper\\
\midrule
64 & $.40$ & $-8$ & $-1.03676,\ .93532$ & 2,944 & 2,970\\
128 & $.80$ & $-11.31371$ & $-1.01291,\ .97206$ & 13,172 & 13,421\\
128 & $.90$ & --- & $-1.11652,\ .87665$ & 5,910 & 6,118\\
256 & $.50$ & $-16$ & $-1.721255,\ -.002603,\ 1.716108$ & 5,394,897 & 5,432,800\\
256 & $.99$ & $-16$ & $-1.004,\ .9883$ & 58,349 & 58,453\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Constructions.}
The last three lower bounds follow from Theorem~\ref{thm:pairs}, spherical averaging in Appendix~\ref{app:mub} and Theorem~\ref{thm:partial256}, respectively. In dimension 64 take 23 complete signed real bases. The exponential sum excluding the target is $126+e^{-8}+22\cdot128\cosh(1)<1.5e^8$. In dimension 128 use 52 equally rotated complex bases with 63 lines each, then add one line in every fourth basis. For these 13,156 keys the two angle progressions of lengths 52 and 13 give the same quadrature bound $U_*$ as in Appendix~\ref{app:mub}. Add four more lines in distinct remaining slots. With $W$ as in \eqref{eq:mub-phase}, the off-target sum for every key is bounded by
\[
 13{,}156U_*-252[W(0)-1]-2+e^{-\rho}+16W(0)<e^\rho/4.
\]
Indeed $W(t)\le W(0)$ by expanding the even powers of sine and cosine. All lines include the four phases.

\paragraph{Polynomial certificates.}
By \eqref{eq:amgm} and Theorem~\ref{thm:boundary}(ii), feasibility implies there are unit vectors $z_i$ such that, for $t_{ij}=\rho z_i^\top z_j$ and $R=\tau^{-1}-1$,
$\sum_{i\ne j}e^{t_{ij}}\le nRe^\rho$.
Let $P(t)=\sum_j c_jt^j$ be the lowest-degree Hermite interpolant of the exponential at the listed nodes, matching derivatives at double nodes. Each simple node is at or to the left of $-\rho$. The interpolation remainder thus gives $f=e^t-P(t)\ge0$ on $[-\rho,\rho]$. Rational enclosures verify $c_j>0$. For $U$ uniform on the unit sphere, put $M=\EE P(\rho U_1)$. Tensor features as in Appendix~\ref{app:mub} give $\sum_{ij}P(t_{ij})\ge n^2M$ by rotational averaging. Hence
\begin{equation}\label{eq:sharper-budget}
 \sum_{i\ne j}f(t_{ij})\le n\big(Re^\rho+P(\rho)-nM\big).
\end{equation}
The resulting bounds $(Re^\rho+P(\rho))/M$ round upward to $2970.525554$, $13421.855574$, $6119.017821$, $5432800.781615$ and $58453.515828$, respectively. The remaining case is $n=6119$ in the third row, where \eqref{eq:sharper-budget} allows at most $167.991547$ total remainder.

\paragraph{An integer matrix estimate.}
The obstruction is related to the \href{https://doi.org/10.1112/blms/9.3.261}{Larman--Rogers--Seidel integrality condition} for exact two-distance sets. Here we need an explicit error bound. Suppose $C,D$ are real symmetric $N\times N$ matrices with equal traces, $C$ is integral, and $\operatorname{rank}(D-\kappa I)\le r<N$. For $.236<\kappa<.237$ and $\|C\|_F^2+r\le r e^{12.8}$ we claim
\begin{equation}\label{eq:integer-bound}
 \|C-D\|_F^2\ge .142(N-r)-1.96r.
\end{equation}
Match the eigenvalues $\lambda_i,\mu_i$ of $C,D$ in sorted order and write $a_i=\lambda_i-\mu_i$. Then $\sum_i a_i=0$ and $\sum_i a_i^2\le\|C-D\|_F^2$ by Hoffman--Wielandt. Choose $N-r$ indices $I$ with $\mu_i=\kappa$. The product of the nonzero eigenvalues of $C$ has absolute value at least one, being up to sign a nonzero characteristic polynomial coefficient. On the remaining $r$ indices replace zeros by ones for the product and apply the arithmetic--geometric mean inequality to the squares. Thus
\[
 \sum_{i\in I,\ \lambda_i\ne0}\log|\lambda_i|\ge-6.4r.
\]
For $y\ne0$, $y^2\ge .84y+.30\log|y|$. Indeed $\log|y|\le |y|/.65-1.43$ by tangency, and the resulting quadratic in $|y|$ is positive. Summing with zero contribution at zero yields
\[
 \sum_{i\in I}a_i^2\ge
 (N-r)\kappa(.84-\kappa)-1.92r-(.84-2\kappa)\sum_{i\notin I}a_i .
\]
The first coefficient exceeds $.142$. Completing the square on the remaining indices costs at most $.4^2r/4$, proving \eqref{eq:integer-bound}.

\paragraph{General form.}
For symmetric $C,D$ of equal trace with $C$ integral, $0<\kappa<1$ and $\operatorname{rank}(D-\kappa I)\le r$ for $1\le r<N$, the same proof with $y^2\ge y+\log|y|$ for $y\ne0$ gives
\[
 \|C-D\|_F^2\ge (N-r)\kappa(1-\kappa)
 -r\left[\frac{(1-2\kappa)^2}{4}+\frac12\log\left(1+\frac{\|C\|_F^2}{r}\right)\right].
\]
Here the logarithm bounds the exceptional product by the same padding argument. For fixed $\kappa$, polynomially bounded $\|C\|_F$ and $r=o(N/\log N)$ the leading coefficient is sharp. Put $k=\lfloor(N-1)\kappa\rfloor$. Take $C$ diagonal with $k$ ones followed by zeros and $D=\operatorname{diag}(\kappa,\ldots,\kappa,k-(N-1)\kappa)$. Both traces equal $k$, the rank correction is one, and the squared error is $N\kappa(1-\kappa)+O(1)$.

\paragraph{From softmax error to an integer matrix.}
Write $u=-1.11652$, $v=.87665$, $g=v-u$, $x=(t-u)/g$ and $h=.27$. The cubic remainder satisfies
\begin{equation}\label{eq:clipped-residual}
 f(t)\ge .29\min\{x^2,(1-x)^2,h^2\}.
\end{equation}
Indeed $A(x)=f(u+gx)/[x^2(1-x)^2]$ extends continuously and increases with $x$. It is $g^4$ times the exponential divided difference at $u,u,v,v,u+gx$, an integral of the exponential of a convex combination of these arguments over the standard simplex. We verify $A(-h)>.30$, $A(0)>.518$ by the second derivative limit, and $A(.2)>.556$. On $[-h,0]$ use $(1-x)^2\ge1$. On $[0,.2]$ use $(1-x)^2\ge.8^2$. On $[.2,1]$ the product $x^2(1-x)^2$ is at least $(1-h)^2$ times the minimum in \eqref{eq:clipped-residual}. For $x>1$ use $x^2\ge1$. Finally $f$ decreases to its first double zero on $t<u$, since $f'$ already has three zeros in $[u,v]$ and $f^{(4)}>0$. This covers $x<-h$ as well.

Mark unordered pairs for which both $|x|$ and $|1-x|$ exceed $h$. Remove one endpoint of each marked pair, with $m$ distinct points removed. Their incident pairs contribute at least $2m\cdot.29h^2$ to the ordered remainder. The budget ensures $N=n-m>129$. On the retained indices write $T=(t_{ij})$ and $J=\mathbf1\mathbf1^\top$. Put
\[
 \kappa=(\rho-v)/g-5\in(.236,.237),\qquad
 D=(vJ-T)/g+\kappa I .
\]
The diagonal of $D$ is $-5$. Round its off-diagonal entries to the nearer of zero and one to form $C$. Then $\|C\|_F^2\le n^2+24n$ and $\operatorname{rank}(D-\kappa I)\le129$. The norm hypothesis of \eqref{eq:integer-bound} holds with $r=129$. On the retained pairs \eqref{eq:clipped-residual} contributes at least $.29\|C-D\|_F^2$. As $2h^2>.142$, the full remainder is at least
\[
 .29\big[2mh^2+.142(n-m-129)-1.96\cdot129\big]
 \ \ge\ 173.3446 .
\]
This contradicts \eqref{eq:sharper-budget} and proves Theorem~\ref{thm:sharper}. The integer step is essential to this particular exclusion. The unrounded cubic quotient is strictly above 6,119.

%% file: mub.tex
\section{Finite retrieval certificates and fast structured attention}\label{app:mub}

We give two independent ways to bound how many positions a single head can address.
The upper certificates cover arbitrary positively weighted keys in the Euclidean
unit ball. This appendix records the initial equal-mass bounds for the centered banks used in the hardware tests. The improved counts in Appendix~\ref{sec:codes} (Theorems~\ref{thm:partial128}--\ref{thm:partial256} and Table~\ref{tab:sharper}) use different dictionaries, masses, and certificates.

For dimension \(d\), put \(\rho=\sqrt d\). For keys \(k_j\) with
\(\|k_j\|\leq 1\) and positive weights \(w_j\), write
\[
 p_i(x)=\frac{w_i\exp(\rho x^\top k_i)}
                  {\sum_j w_j\exp(\rho x^\top k_j)},\qquad \|x\|\leq 1.
\]
Let \(N(d,\tau)\) be the maximum number of distinct positions for which
\(\max_x p_i(x)\geq\tau\), optimized over all finite dictionaries.
Each position can have its own witnessing query. In standard scaled
dot-product attention the input queries and keys would be \(\sqrt d\,x\)
and \(\sqrt d\,k_i\), respectively.

\begin{proposition}\label{prop:mub-counts}
For the indicated dimensions and targets, \(N(d,\tau)\) belongs to the
closed integer intervals in Table~\ref{tab:mub-counts}.
\end{proposition}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rrrrll@{}}
\toprule
\(d\) & \(\tau\) & Lower & Upper & Lower construction & Hermite nodes \\
\midrule
64 & .50 & 1,976 & 2,019 & 16 real bases & \(-1.122,\ 0.862\)\\
64 & .90 & 256 & 280 & 2 real bases & \(-2.606,\ 0.272\)\\
64 & .99 & 38 & 38 & Simplex & \(-0.214\)\\
\addlinespace
128 & .50 & 49,793 & 51,569 & Spherical average & \(-2.786,\ -0.598,\ 1.255\)\\
128 & .90 & 5,904 & 6,119 & 24 complex bases & \(-1.117,\ 0.877\)\\
128 & .99 & 604 & 692 & 3 complex bases & \(-2.827,\ 0.275\)\\
128 & .999 & 93 & 93 & Simplex & Simplex bound\\
\addlinespace
256 & .50 & 5,394,897 & 5,436,810 & Spherical average & \(-1.756,\ -0.033,\ 1.690\)\\
256 & .90 & 599,433 & 610,967 & Spherical average & \(-2.076,\ -0.295,\ 1.466\)\\
256 & .99 & 58,348 & 58,756 & 114 real bases & \(-1.033,\ 0.962\)\\
\bottomrule
\end{tabular}
\caption{Initial equal-mass constructions and upper certificates. The decimal nodes are exact rationals.
Spherical averaging proves existence. The basis and simplex rows have explicit
centered constructions.}\label{tab:mub-counts}
\end{table}

\subsection{A Gaussian energy inequality on the ball}

Write \(a=\tau^{-1}-1\) and \(G(u,v)=\exp(-\rho\|u-v\|^2/2)\).
If \(n\) positions meet the threshold, discard all other positions, which
only increases the retained probabilities. Choose a witnessing query \(x_i\)
for each position. Define
\[
 z_i=(x_i+k_i)/2,\qquad R_{ij}=p_j(x_i)/p_i(x_i).
\]
Every off-diagonal row sum of \(R\) is at most \(a\). Cancellation of the
weights and the arithmetic--geometric mean inequality give
\[
 \frac{R_{ij}+R_{ji}}{2}
 \geq \sqrt{R_{ij}R_{ji}}
 =\exp\!\left[-\frac{\rho}{2}(x_i-x_j)^\top(k_i-k_j)\right]
 \geq G(z_i,z_j).
\]
Here \(\|(u+v)/2\|^2-u^\top v=\|(u-v)/2\|^2\). Thus
\begin{equation}\label{eq:mub-cost}
 \sum_{i\ne j}G(z_i,z_j)\leq na.
\end{equation}
For \(n>1\) the mean off-diagonal squared distance is at most \(2n/(n-1)\),
since the sum is \(2n\sum_i\|z_i\|^2-2\|\sum_i z_i\|^2\leq 2n^2\).
Jensen's inequality gives the necessary condition
\begin{equation}\label{eq:mub-simplex}
 (n-1)\exp[-\rho n/(n-1)]\leq a.
\end{equation}
The left side increases strictly in \(n\), and for \(n\leq d+1\) the
condition suffices by taking a regular unit simplex and \(x_i=k_i\).
At \(d=128,\ \tau=.999\), it holds for \(93\) and fails for \(94\).
Likewise a simplex of size \(38\) works for \(d=64,\ \tau=.99\).

For another lower bound let \(U\) be uniform on the unit sphere and
\(M_d(t)=\mathbb E\exp(tU_1)\). Take an \(n\)-tuple of unit vectors
minimizing the total off-diagonal Gaussian energy. This minimum exists
by compactness. At any position, the sum of interactions with the other
points cannot exceed the mean obtained by replacing this position by
\(U\). Thus the sum is at most \((n-1)e^{-\rho}M_d(\rho)\) for every
position. With equal weights and \(x_i=k_i\) these are the off-diagonal
row sums relative to the diagonal. It follows that
\begin{equation}\label{eq:mub-spherical}
 N(d,\tau)\ \geq\ 1+\left\lfloor a e^\rho/M_d(\rho)\right\rfloor.
\end{equation}

\subsection{Hermite certificates with radial normalization}

The midpoints \(z_i\) need not have unit norm. We build a positive
semidefinite minorant on the entire ball to control this loss of radius.
Let \(P(t)=\sum_{j=0}^L c_jt^j\) interpolate both the exponential and its
derivative at all nodes of one row of Table~\ref{tab:mub-counts}. With
\(h\) nodes use \(L=2h-1\). The Hermite remainder is
\[
 e^t-P(t)=\frac{e^\xi}{(L+1)!}\prod_{\text{nodes }u}(t-u)^2\geq 0
\]
for some \(\xi\) between the extreme arguments, with equality at the nodes.
Write \(M(t)=\mathbb E P(tU_1)\) and define
\[
 C=\max_{\substack{0\leq j\leq L-2\\ j\ {\rm even}}}
       \frac{(j+2)(j+1)c_{j+2}}{(d+j)c_j},
\]
using zero for the empty maximum.

\begin{lemma}\label{lem:mub-hermite}
Suppose \(c_j>0\) for every \(j\), \(C\rho\leq 1\), and
\(P'(t)/P(t)\geq C\rho\) on \(0\leq t\leq\rho\). Then
\[
 N(d,\tau)\leq\left\lfloor\frac{a e^\rho+P(\rho)}{M(\rho)}
                    \right\rfloor.
\]
\end{lemma}

\begin{proof}
The even sphere moments satisfy
\(\mathbb E U_1^{j+2}/\mathbb E U_1^j=(j+1)/(d+j)\).
This follows by writing a standard Gaussian as independent radius
and uniform direction and comparing its coordinate and radial moments.
Odd moments vanish. Coefficient comparison gives \(M'(t)\leq CtM(t)\)
for \(t\geq0\). For \(r=\|u\|\), \(s=\|v\|\), set
\[
 b(r)=M(\rho)/M(\rho r),\qquad
 H(u,v)=e^{-\rho}b(r)b(s)P(\rho u^\top v).
\]
Integration gives
\(\log b(r)\leq C\rho^2(1-r^2)/2\leq\rho(1-r^2)/2\).
Consequently \(H\leq G\) on the ball, including points where \(P\) is
negative. On the diagonal,
\[
 \frac{d}{dr}\log H(u,u)
 =2\rho\left[r\frac{P'(\rho r^2)}{P(\rho r^2)}
                -\frac{M'(\rho r)}{M(\rho r)}\right]\geq 0.
\]
Hence \(H(u,u)\leq e^{-\rho}P(\rho)\).

The tensor features
\(e^{-\rho/2}b(r)\sqrt{c_j\rho^j}\,u^{\otimes j}\), taken in direct sum,
have inner product \(H\). Averaging a probability law over orthogonal
rotations cannot increase its \(H\)-energy, by convexity of the squared norm
of its feature mean. Conditional on radii \(r,s\), two independent draws
from the averaged law have mean interaction
\[
 e^{-\rho} b(r)b(s)M(\rho rs)\geq e^{-\rho}M(\rho).
\]
Indeed, normalize the terms of \(M(\rho)\) to a probability law on even
powers \(J\). Then \(r^J\) and \(s^J\) are both nonincreasing functions of
\(J\), so their covariance is nonnegative. Apply the energy bound to
the uniform measure on the \(z_i\), and remove the diagonal to obtain
\[
 \sum_{i\ne j}G(z_i,z_j)
 \geq n^2 e^{-\rho}M(\rho)-n e^{-\rho}P(\rho).
\]
Combining this with \eqref{eq:mub-cost} proves the result.
\end{proof}

\paragraph{Exact rational checks.}
The nodes were suggested by numerical optimization. Validity uses only
the rational numbers in Table~\ref{tab:mub-counts}, with no optimality
assumption. We carried out the following
checks using integer and rational arithmetic. Enclose \(\rho\) between
\(10^{-35}\lfloor\sqrt{10^{70}d}\rfloor\) and that number plus \(10^{-35}\).
For \(0\leq t<201\), enclose \(e^t\) between its degree-199 Taylor sum
and that sum plus \(t^{200}/[200!(1-t/201)]\), using reciprocals for
negative arguments. Inverting the rational Hermite system and bounding
each linear combination gives \(0<\ell_j\leq c_j\leq h_j\).
Use \(h_{j+2}/\ell_j\) in the definition of \(C\) to obtain \(C^+\).
For \(R\) the upper endpoint of the radius interval let
\[
 m_0=\min_{0\leq j<L}\frac{(j+1)\ell_{j+1}}{h_j},
 \qquad B_0=\sum_{j<L}\ell_j R^j .
\]
The derivative dominates \(m_0\) times \(P\) with the last term removed,
and the share of that term increases with nonnegative \(t\). Thus the
lower certificate for \(P'/P\) is \(m_0 B_0/(B_0+h_LR^L)\).
We check that it exceeds \(C^+R\) and \(C^+R\leq1\).
For \(d=128\) and the three interpolated rows in table order, the
derivative bounds exceed \(0.300421,0.226482,0.182804\), respectively,
while the corresponding \(C^+R\) are below
\(0.092260,0.106551,0.076386\). Lemma~\ref{lem:mub-hermite} uses upper
endpoints in the numerator and a lower endpoint in the denominator.
For \eqref{eq:mub-spherical}, the successive term ratio of
\(M_d(\sqrt d)\) is \(d/[2(j+1)(d+2j)]\). Beyond term 40 it is below
one half, so a second copy of term 40 bounds the remaining tail.

\subsection{Mutually unbiased bases in the softmax sum}

For an equal-weight dictionary of unit vectors it suffices to check that
\[
 C_i=\sum_{j\ne i}\exp(\rho k_i^\top k_j)\leq a e^\rho
 \qquad\text{for every }i.
\]
The corresponding diagonal mass is \(e^\rho/(e^\rho+C_i)\).
Mutually unbiased bases are classical. The following constructions control
the exponential sums using signs and phases. A bound using only the
largest pairwise overlap discards this information.

\paragraph{Complex dimension 64, real dimension 128.}
Let \(F=\mathbb F_2[X]/(X^6+X+1)\), with coordinates in the power basis.
The modulus has no root in \(\mathbb F_2\). A root of degree two would
have cube one, contradicting the equation. A root of degree three would
have seventh power one and would therefore satisfy \(X^2+X+1=0\).
This rules out every factor of degree at most three. Let \(\ell\) extract
the constant coefficient. For \(a'\in F\) the binary symmetric matrix
\(A_{a'}\) represents the form \((x,y)\mapsto\ell(a'xy)\).
Differences of distinct such matrices are nonsingular, since for
\(x\ne0\) and \(a'\ne b'\), \((a'-b')xy\) ranges over \(F\) as \(y\)
varies.

With \(\mathrm i^2=-1\), define the basis indexed by \(a'\) via its
vectors \(u_{a',b}\), \(b\in F\), having coordinates
\[
 u_{a',b}(x)=\tfrac18\,\mathrm i^{\,x^\top A_{a'}x+2b^\top x},
 \qquad x\in F.
\]
The exponent is evaluated over the integers modulo four on binary
representatives. Within one basis, orthogonality follows by summing
binary characters. For two distinct bases the inner product times
64 is a sum of fourth roots of unity with exponent \(q(x)\), the
difference of the corresponding forms. For binary addition \(\oplus\),
\[
 q(x\oplus h)-q(x)\equiv q(h)+2x^\top(A_{a'}-A_{b'})h\pmod 4.
\]
Expanding the squared modulus of the sum and grouping pairs by their
shift \(h\), the sum over \(x\) vanishes for every nonzero \(h\) by
nonsingularity. The zero shift gives 64. A Gaussian integer with squared
modulus 64 belongs to \(\{\pm8,\pm8\mathrm i\}\), by successive division
by two of both coordinates. Hence the cross-basis overlaps are fourth
roots of unity divided by eight.

Use \(g\) bases indexed by integers \(j=0,\ldots,g-1\) in the binary
representation. Rotate all vectors in basis \(j\) by \(e^{\mathrm i\theta_j}\),
where \(\theta_j=\pi j/(2g)\). For each selected vector retain the four
phases \(1,-1,\mathrm i,-\mathrm i\), represented by concatenating real
and imaginary parts. If \(N_j\) is the resulting number of real rows
in group \(j\), each such row has one antipode and \(N_j-2\) orthogonal
neighbors in its group. For a different group the four scaled dot
products are, up to order, \(\pm\sqrt2\cos t,\pm\sqrt2\sin t\) with
\(t\) the difference of rotation angles. Thus
\begin{align}
 W(t)&=\tfrac12\left[\cosh(\sqrt2\cos t)+\cosh(\sqrt2\sin t)\right],
 \nonumber\\
 C_i&=N_j-2+e^{-\rho}+\sum_{k\ne j}N_k W(\theta_k-\theta_j),
 \qquad i\text{ in group }j. \label{eq:mub-phase}
\end{align}

For \(\tau=.99\) use three bases with \(50,50,51\) complex lines,
giving \(200,200,204\) real rows. All cross terms have the same
\(W_1=[\cosh(\sqrt{3/2})+\cosh(\sqrt{1/2})]/2>1\).
The largest \(C_i\) equals \(198+e^{-\rho}+404W_1\).

For \(\tau=.90\) use 24 bases alternating 61 and 62 lines. This places
244 real rows at each angle and four additional rows at every odd angle.
The mean of \(W\) over \(R'\) equally spaced angles of step \(\pi/(2R')\),
with arbitrary initial angle, equals the mean of \(\exp(\sqrt2\cos t)\)
over \(4R'\) equally spaced directions. For \(R'\geq12\), all nonconstant
Fourier modes through degree 47 vanish. The even moments through degree 46
equal the circular moments, and odd moments vanish by antipodal symmetry.
An upper bound follows by bounding the remaining even terms geometrically,
\[
 U_*=\sum_{j=0}^{23}\frac{1}{2^j(j!)^2}+\frac{2^{25}}{48!}.
\]
Apply this bound to both angle progressions of lengths 24 and 12 in
\eqref{eq:mub-phase}, first adding and then removing the same-group
term. Since \(W(0)>1\), this gives
\(C_i\leq5904U_*-244[W(0)-1]-2+e^{-\rho}\).

\paragraph{Real dimensions 64 and 256.}
Write \(d=2^h\) with \(h\) even and \(F=\mathbb F_{2^{h-1}}\).
Let \(\operatorname{Tr}\) be its binary trace. On \(F\times\mathbb F_2\)
consider the binary forms indexed by \(c\in F\),
\[
 B_c((x,t),(y,s))=\operatorname{Tr}(c^2xy)+
 \operatorname{Tr}(cx)\operatorname{Tr}(cy)+
 t\operatorname{Tr}(cy)+s\operatorname{Tr}(cx).
\]
They are alternating since \(\operatorname{Tr}(z^2)=\operatorname{Tr}(z)\).
For \(c\ne c'\), a kernel element \((x,t)\) of \(B_c+B_{c'}\) must satisfy
\(\operatorname{Tr}((c+c')x)=0\) by varying \(s\).
Put \(z=\operatorname{Tr}(cx)=\operatorname{Tr}(c'x)\). Varying \(y\)
gives \((c+c')^2x+(z+t)(c+c')=0\) by nondegeneracy of the trace
pairing, since multiplication by a nonzero element is bijective and
\(\operatorname{Tr}(1)=1\) in this odd extension degree. Taking traces
of \((c+c')x=z+t\) gives \(z+t=0\), whence \(x=0\) and \(t=0\).

In any binary basis define real vectors indexed by binary \(b\) by
\[
 Q_c(p)=\sum_{i<j}B_c(e_i,e_j)p_i p_j,\qquad
 v_{c,b}(p)=d^{-1/2}(-1)^{Q_c(p)+b^\top p}.
\]
Within a basis, binary character orthogonality applies. Across bases,
squaring the character sum and grouping by shifts as above leaves just
the zero shift, by nonsingularity of \(B_c+B_{c'}\). This gives \(d/2\)
bases with cross-basis overlap magnitude \(1/\sqrt d\).

Distribute \(n/2\) lines as evenly as possible among \(g\) bases and
retain both antipodes of every line. The smallest group has
\(N_{\min}=2\lfloor n/(2g)\rfloor\) rows. Since each cross-basis pair of
signs contributes \(2\cosh(1)\), the maximum interference is
\[
 \max_i C_i=N_{\min}-2+e^{-\rho}+(n-N_{\min})\cosh(1).
\]
For the real rows of Table~\ref{tab:mub-counts} use
\((n,g)=(1976,16),(256,2),(58348,114)\).

\paragraph{Verification of the lower constructions.}
We bound each displayed \(C_i\) from
above and \(a e^\rho\) from below by rational arithmetic.
For \(0\leq x\leq2\), use the first 24 terms of
\(\cosh(\sqrt x)=\sum_{j\geq0}x^j/(2j)!\) with remainder bounded by
\(2^{25}/48!\). The resulting lower bounds on the minimum probability
in dimension 128 for \(5904,604,93\) rows are respectively
\(0.900036767\), \(0.990019125\), and \(0.999008099\). In real dimensions 64 and 256
the three minima in the preceding paragraph are at least
\(0.500007225\), \(0.902097946\), and \(0.990000219\). Together with the Hermite
certificates, \eqref{eq:mub-simplex} and \eqref{eq:mub-spherical}, this
proves Proposition~\ref{prop:mub-counts}.

\subsection{Walsh transforms for arbitrary queries}\label{app:mub-walsh}

Let \(H_{b,x}=(-1)^{b^\top x}\) be the unnormalized Walsh matrix. In a
real basis the pre-scaled first row \(f\) is a sign vector. For any
query \(u\), the scores of the entire basis are \(H(f\odot u)\).
Retain the required prefix and its negative. In the realification of
complex dimension 64, identify \(u\) with a complex 64-vector and
let \(f\) be the first rotated line scaled by \(\sqrt{128}\). Compute
\(H(\overline f\odot u)\) using two real transforms. The four score blocks
are the retained real part, its negative, the retained imaginary part
and its negative. These identities hold for general queries, including
queries unrelated to the stored addresses.

Each transform uses \(\log_2 q\) rounds of sum and difference butterflies
on a vector of length \(q\). For \(g\) groups in dimension \(d\), scoring
costs \(O(gd\log d+n)\) operations per query. Dense value aggregation
still costs \(O(np)\) for \(p\) value channels. The structured plan
stores \(g\) pre-scaled rows of \(d\) single-precision coefficients and
\(g\) signed 32-bit lengths. It applies only to dictionaries with this
algebraic structure.

\paragraph{Storage accounting.}
A dense float32 key array occupies \(4nd\) bytes versus \(4g(d+1)\)
for the structured plan. Both retain \(4np\) bytes of values.
At \(n=5904,d=p=128\), the persistent totals are \(6{,}045{,}696\)
and \(3{,}035{,}232\) bytes, respectively. At \(n=58348,d=256,p=128\)
they are \(89{,}622{,}528\) and \(29{,}991{,}368\) bytes.
Batch size \(B\) requires \(4Bn\) bytes of materialized scores and a
\(4B\)-byte reduction buffer for full attention. An in-place butterfly
implementation requires \(4d\) bytes of workspace reused across rows.
Input and output arrays use \(4Bd\) and \(4Bp\) bytes. These are explicit
array payloads. They exclude Python object headers, alignment, library
scratch, benchmark reference copies and allocator overhead. They do not
measure process peak memory.

%% file: flagship-binding-details.tex
\section{Exact Leech-shell binding calculations}
\input{shellmargin}
\input{shellexact}

%% file: shellmargin.tex
\subsection{An exact worst-case margin for 196,560 records}\label{sec:shellmargin}
A probability of .9 is a sufficient condition for approximate recall. It does not determine the score against the most competitive wrong value. For the largest example of Table~\ref{tab:univ} we can calculate the latter for every binding, using the same symmetry that gave the capacity result.

\begin{proposition}[Leech keys and values]\label{prop:shellmargin}
Use the unit Leech shell as both key and value codebooks, matching probes, uniform masses and $\rho=21.35888$. Over all $196{,}560!$ assignments, all addresses and all competitors, the minimum inner-product score gap lies in
\[
 [0.401182286147,\ 0.401182286148].
\]
The worst Euclidean reconstruction error lies between $0.148817550078$ and $0.148927919742$.
\end{proposition}
\begin{proof}
Let $a$ be the assigned unit value, $b$ a competitor, $p$ the target probability and $w$ the list of the other probabilities in descending order. Write the output as $pa+y$. If $a^\top b=1/2$, then $z=a-b$ belongs to the same normalized shell. Indeed the unscaled difference is a lattice vector with the squared norm of a shortest nonzero vector. Therefore the projections $z^\top v$ across the codebook have exactly the distribution in Section~\ref{sec:universal}. Delete one entry of $1/2$ for $a$ and sort the rest in increasing order to form $h$. By the rearrangement inequality the smallest possible gap against $b$ is $p/2+w^\top h$, and an assignment realizes it. For every other competitor, $1-a^\top b\ge3/4$ gives gap at least $3p/4-2(1-p)>.475$.

For the error, delete one entry of 1 instead, sorting the remaining projections along $a$ to obtain $h_0$. Then $a^\top y\ge w^\top h_0$ and equality is attainable. Projecting the error along $a$ gives a worst-case lower bound $1-p-w^\top h_0$. To obtain the other endpoint, for any unit $u$ define $M_8=\sum_v \max(0,u^\top v)^8$. By antipodality and the spherical 11-design property, $M_8$ is independent of $u$ and can be evaluated at a shell point. H\"older's inequality gives
\[
 \|y\|\le M_8^{1/8}\left(\sum_j w_j^{8/7}\right)^{7/8},
 \qquad
 \|pa+y-a\|^2\le (1-p)^2-2(1-p)w^\top h_0+\|y\|^2 .
\]
All sums use at most seven distinct projection levels. We use rational exponential enclosures and bisection for positive roots.
\end{proof}
This finite result requires the specified value code. One can store an external payload under the recovered value label. A value vector emitted by a pretrained model need not belong to the shell.

%% file: shellexact.tex
\subsection{Sharp reconstruction error from five exceptional values}\label{sec:shellexact}

For the same code, the preceding error bracket is narrow enough to
determine the order of the value projections at a worst assignment.
Only five choices of value then affect the error vector.

\begin{theorem}[Maximum error over all bindings]\label{thm:shellexact}
Under the hypotheses of Proposition~\ref{prop:shellmargin}, let $p$ be the common target probability and define
\[
 r=(-1/2,-1/4,0,1/4,1/2),\qquad
 m=(4600,47104,93150,47104,4600).
\]
Let $q_i=p\exp[-\rho(1+r_i)]$ for $1\le i\le5$, $q_6=p e^{-2\rho}$
and $\delta_i=q_i-q_{i+1}$. Put
\[
 L=1-p+q_1-\sum_{i=1}^5 r_i(m_iq_i-\delta_i),\qquad
 H_{ij}=\begin{cases}
 1 & i=j,\\
 1/4 & |i-j|=3,\\
 1/2 & \text{otherwise}.
 \end{cases}
\]
The largest Euclidean error over all addresses and permutations is
\[
 \mathcal E_{\max}=\sqrt{L^2+\delta^\top(H-rr^\top)\delta}
 \ \in\ [0.14881755115480439457,\ 0.14881755115480439458],
\]
where $r,\delta$ are column vectors.
\end{theorem}

\begin{proof}
Fix a maximizer, with assigned target $a$, error $e=(1-p)a-y$ and
$u=e/\|e\|$. The radial lower bound in Proposition~\ref{prop:shellmargin}
gives $\|e\|>0.1488$. Its H\"older estimate gives $\|y\|<0.0492$.
Consequently
\[
 (1-p)u^\top a=\|e\|+u^\top y>0.0996,\qquad
 u^\top a>0.996,\qquad \|u-a\|<0.09.
\]
Two distinct projection levels along $a$ differ by at least $1/4$.
Moving from $a$ to $u$ changes their pairwise difference by at most
$2\|u-a\|<1/4$, preserving the strict order between levels.

Keeping $a$ fixed, the maximizing permutation must also maximize
$u^\top e$, since any larger projection would imply a larger norm.
It therefore pairs the largest probabilities with the lowest projections
along $u$. The non-target probabilities in decreasing order have
multiplicities $(m_1,\ldots,m_5,1)$, while the value levels in increasing
order along $a$ have multiplicities $(1,m_1,\ldots,m_5)$.
Thus $-a$ gets $q_1$. At level $r_i$, all values get $q_i$ except for
one $v_i$ that gets $q_{i+1}$.

The sum of the vectors at level $r_i$ is $m_i r_i a$. Indeed,
interpolate its level indicator on the seven projections by a polynomial
of degree at most six. Multiplying by the value vector gives a polynomial
of degree at most seven. By the design identity the average is the
spherical average, which is parallel to $a$ by rotation invariance.
Taking the inner product with $a$ fixes the coefficient. Hence
\[
 e=L a+\sum_{i=1}^5\delta_i(v_i-r_i a).
\]
The Gram matrix of the $v_i$ is bounded entrywise by $H$.
Distinct shell points have inner product at most $1/2$. Also $a+v_1$
and $v_5-a$ are shell points by the shortest-vector argument above.
Their respective inner products with $v_4$ and $v_2$ are
$1/4+v_1^\top v_4$ and $1/4+v_5^\top v_2$. Each is at most $3/4$,
so neither can equal one and both are at most $1/2$. This proves
the two improved entries. All $\delta_i$ are positive, so replacing
the Gram matrix by $H$ bounds the squared error from above.

Equality holds simultaneously in all these inner products. Write $e_j$ for the standard basis in 24 dimensions and set $u=\sqrt{32}$. One attaining configuration is
\[
\begin{aligned}
ua&=4(e_1+e_2),& uv_1&=4(-e_1+e_3),\\
uv_3&=4(e_3-e_6),& uv_5&=4(e_2+e_3),\\
\end{aligned}
\]
\[
\begin{aligned}
uv_2&=2(-e_1+e_3-e_6+e_9+e_{10}+e_{11}+e_{12}+e_{13}),\\
uv_4&=2(e_2+e_3-e_6-e_8+e_9+e_{12}+e_{15}+e_{17}).
\end{aligned}
\]
For the extended binary Golay code generated before extension by $1+x+x^5+x^6+x^7+x^9+x^{11}$, these two eight-element supports are obtained from messages $1+x$ and $x+x^5$, respectively. Coordinates start with the constant term and end with the parity bit.
Give these five exceptional values the indicated lower probabilities
and fill each remaining level arbitrarily as above. The multiplicities
match, so this is a permutation attaining the bound.

We verified the Gram matrix, built
the full permutation and enclosed its error by summing the assigned
coordinates separately from the formula. Both checks use rational
intervals with integer bisection for roots. We also verified the shell histograms and closure under
differences of nearest neighbors using 1,059 representatives. The 12
Golay generator sign changes preserve the shell. Restricting the
generators to a representative's nonzero coordinates gives its orbit
size as two raised to the binary rank. The representatives have distinct
absolute coordinate vectors, and the sizes sum to
$276\cdot4+759\cdot128+24\cdot4096=196{,}560$.
\end{proof}

%% file: finite-leech-binding-proof.tex
\section{Proof of the exact finite Leech optimum}\label{app:finite-leech-binding}

\begin{lemma}[A boundary principle for two Gaussians]\label{lem:two-gaussian-boundary}
Let \(d,\rho,\beta>0\) with \(d\) an integer. Suppose there is \(w>0\) with \(\rho+2w<d\) and \(w\beta/2\ge e^{-1-w}\). Then every minimum over \(N\ge2\) labeled unit-ball points of the ordered off-diagonal energy for
\[
 \Phi(t)=\beta e^{-\rho t/2}+e^{-\rho t}
\]
lies on the sphere, where \(t\) denotes squared distance.
\end{lemma}

\begin{proof}
If a minimizing coordinate \(x\) were interior, fix the other points \(y_j\), \(j\ne i\), and let \(t_j=\|x-y_j\|^2\). Normalize \(B_j=\beta e^{-\rho t_j/2}+2e^{-\rho t_j}\) into probabilities. Stationarity gives \(x=\EE y_j\), hence \(\EE t_j=\EE\|y_j\|^2-\|x\|^2\le1\). For the one-coordinate potential \(F(x)=\sum_j\Phi(t_j)\) set \(u_j=\rho t_j/2\). Differentiating gives
\[
 \frac{\Delta F}{\rho\sum_j B_j}
 =\rho\EE t_j-d+\EE\frac{2u_j}{1+(\beta/2)e^{u_j}}.
\]
The fraction is at most \(2w\). For \(u\le w\) this follows from the denominator being at least one. For \(u>w\), it follows from \((u-w)e^{-u}\le e^{-1-w}\le w\beta/2\). Thus the Laplacian is strictly negative, impossible at an interior local minimum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-leech-binding}]
Every off-address Gaussian odds entry is in \((0,1)\), so \(0<b<a\). Thus \(h=(a^2+b)/(1+a)^2<1\) and \(\beta=2(a-b)/(1+a)>0\). For any \(N\)-record design define \(M_{ij}=P_{ij}/P_{ii}\), \(X_i=\sum_{j\ne i}M_{ij}\), and \(Z_i=\sum_{j\ne i}M_{ij}^2\). A bar below denotes the mean over rows. The midpoint inequality for opposite odds and the arithmetic--geometric mean inequality give
\begin{equation}\label{eq:finite-leech-energy}
 \beta\overline X+\overline Z
 \ \ge\ \frac1N\sum_{i\ne j}\Phi\bigl(\|z_i-z_j\|^2\bigr),\qquad
 z_i=(x_i+k_i)/2 .
\end{equation}
For the stated interval, the rational enclosures verify Lemma~\ref{lem:two-gaussian-boundary} with \(w=5/4\), so the global minimum of the energy is spherical. At \(N=n_0\), universal optimality for this strictly completely monotone potential gives the lower bound \(\beta a+b\) on the right of \eqref{eq:finite-leech-energy}. Equality of the spherical energy forces a congruent Leech shell by the uniqueness conclusion of Cohn--Kumar~\cite[Theorem~1.2 and Table~1]{cohn}. At \(N\ge n_0\), averaging the same bound over all \(n_0\)-subsets shows that the right side is at least \((N-1)(\beta a+b)/(n_0-1)\). The subset argument applies directly to unit-ball midpoints because the \(n_0\)-point equality holds on the whole ball.

Let \(E=\sigma^{-1}\max_{i,\pi}\|y_i^\pi-v_{\pi(i)}\|\), where \(\pi\) ranges over all bijections of the \(N\) value labels to key positions. Proposition~\ref{prop:finite-minimax-values} gives
\[
 H_i=\frac{X_i^2+Z_i}{(1+X_i)^2}\le h_N:=E^2(1-1/N).
\]
The exact tangent expansion now gives
\begin{equation}\label{eq:finite-leech-tangent}
 (H_i-h)(1+X_i)^2
 =\beta(X_i-a)+(Z_i-b)+(1-h)(X_i-a)^2.
\end{equation}
At \(N=n_0\), the assumption \(E\le\epsilon_0\) gives a nonpositive left side on every row. The mean right side is nonnegative by \eqref{eq:finite-leech-energy}, so equality holds throughout. This rules out \(E<\epsilon_0\). A Leech shell with tied keys and probes and equal masses has row odds \(a,b\). Let \(u_j\) be unit vectors forming a centered regular simplex. The values \(v_j=\sqrt{1-\sigma^2}\,e+\sigma u_j\), where \(e\) is a common orthogonal unit vector if \(\sigma<1\), attain \(E=\epsilon_0\) on every assignment. The simplex Gram matrix also gives the stated margin because the largest off-diagonal odds are \(q_0\).

For equality, the minimizing midpoints must be a Leech shell on the sphere. A midpoint on the unit sphere forces the corresponding key and probe to coincide there. Equality in the paired arithmetic--geometric mean implies \(M_{ij}=M_{ji}\). Tied spherical inputs have symmetric Gaussian odds before the factor \(w_j/w_i\), so all masses coincide.

To identify the value codebook, fix one Leech row and put \(c=P_i-e_i\), with \(e_i\) now the \(i\)-th standard basis vector in the record index space. Write \(G\) for the value Gram matrix. Equality in the row's mean bound implies that \(c^\top G_\pi c\) is constant over permutations \(\pi\). The vector \(c\) has two disjoint pairs of positions with unequal coefficients, because the target coefficient is negative and the off-target shell contains distinct odds with positive multiplicities. Assign any four distinct labels \(a',b',c',d'\) to those positions. The mixed difference of the four permutation outcomes under the two independent swaps is the product of the two nonzero coefficient differences, times \(2(G_{a'c'}-G_{a'd'}-G_{b'c'}+G_{b'd'})\). Thus every such four-label Gram difference vanishes.

For any distinct labels \(a',b'\), the difference \(G_{a'j}-G_{b'j}\) is constant over \(j\notin\{a',b'\}\). These constants are additive because \(n_0\ge4\) lets us compare three labels at a fourth. Choosing a base label and using symmetry then gives \(G_{ij}=u_i+u_j+C\) for \(i\ne j\), for some real \(u_i,C\). Since \(G_{ii}=1\) and \(\sum_j c_j=0\), the squared error reduces to \(\sum_j(1-C-2u_{\pi(j)})c_j^2\). The squared coefficients are not all equal: the absolute target coefficient equals the sum of at least two positive off-target coefficients, so exceeds any one of them. Swapping labels at positions with unequal squared coefficients shows that every \(u_i\) coincides. The common off-diagonal Gram entry is \(1-n_0\sigma^2/(n_0-1)\) by the prescribed dispersion. Its eigenvalue on the constant vector is \(n_0(1-\sigma^2)\) and on its orthogonal complement it is \(n_0\sigma^2/(n_0-1)\). This proves the exact rank and the stated description of every optimal value codebook. At smaller fixed width, a sequence approaching normalized error \(\epsilon_0<1\) would have uniformly bounded row odds \(X_i\) by the mean error inequality. Normalize the positive masses to sum to one and choose a largest mass. For every smaller mass \(w_i\), the odds to that largest column are at least \(e^{-2\rho}\max_j w_j/w_i\), because the logits lie in \([-\rho,\rho]\). Hence every mass in the sequence is bounded away from zero at this fixed \(N=n_0\) and \(\rho\). Compactness of the keys, probes, unit values of prescribed dispersion, and the restricted mass vectors would give a convergent subsequence attaining the optimum at smaller width, contradicting the rank calculation.

For \(N>n_0\), \(X_i/(1+X_i)\le E\), so for \(E<1\) we have \((1+X_i)^2\le(1-E)^{-2}\). If \(h_N<h\), \eqref{eq:finite-leech-tangent} contradicts the averaged energy bound immediately. Otherwise the same two inequalities require
\begin{equation}\label{eq:finite-leech-exclude}
 \frac{N-n_0}{n_0-1}(\beta a+b)(1-E)^2\le E^2(1-1/N)-h.
\end{equation}
At \(E=\epsilon_0\), the right side is \(h(N-n_0)/(N(n_0-1))\). After canceling the common factor, this violates the certified inequality \((\beta a+b)(1-\epsilon_0)^2>h/(n_0+1)\) for the whole score interval. The same exclusion holds if \(E\) decreases, since the right side of \eqref{eq:finite-leech-exclude} decreases and the left increases. At the central scale \(\rho=21.35888\), the enclosure script checks that for \(E=0.1000102\) the difference of left and right in \eqref{eq:finite-leech-exclude} is positive at \(N=n_0+1\) and has positive derivative for all real \(N\ge n_0+1\). This establishes the claimed gap for every larger cardinality. The same two checks at \(E=0.1\), with uniform rational enclosures over \([21.359094,21.359098]\), give the exact count at that tolerance. Finally \(a\) and \(b\) are strictly decreasing in \(\rho\), and \((a^2+b)/(1+a)^2\) increases in each argument when \(a>b>0\), as follows by differentiation along the curve. Hence \(\epsilon_0\) decreases strictly. The enclosing endpoint tests locate \(\rho_{.1}\), where the general rigidity statement applies.
\end{proof}

%% file: binding-density-proof.tex
\section{Proof of the fixed-dimensional reconstruction law}\label{app:binding-density}

\paragraph{Reconstruction converse.}
Write \(r=\sqrt\rho\), \(A=v_dr^d\), \(M_{ij}=P_{ij}/P_{ii}\), and \(S_{i,c}=\sum_{j\ne i} M_{ij}^{c}\) for \(c>0\). In particular, \(P_{ii}=(1+S_{i,1})^{-1}\). The uniform-permutation identity in Theorem~\ref{thm:bind}, now with centered unit values, shows that
\[
 \frac{n}{n-1}\,\frac{S_{i,1}^2+S_{i,2}}{(1+S_{i,1})^2}\le\varepsilon^2
 \qquad(n\ge2).
\]
In particular \(S_{i,1}\le\varepsilon/(1-\varepsilon)\) for each row. At the rescaled midpoints \(x_i'=r(x_i+k_i)/2\), the same pairing as in Theorem~\ref{thm:profile} gives
\[
 \overline S_c:=\frac1n\sum_i S_{i,c}\ \ge\
 \frac1n\sum_{i\ne j}e^{-c\|x_i'-x_j'\|^2/2}.
\]
Apply the pairing within any fixed unit cube at \(c=1\). The \(h\) labels there contribute at least \(h(h-1)e^{-d/2}\) to the restricted sum, and at most \(h\varepsilon/(1-\varepsilon)\). The resulting unit-cube occupancy bound applies for every \(c\) in Lemma~\ref{lem:gaussian-volume}.

For every \(s>0\) we have \(0<A_2(s)<A_1(s)\). Both sums are strictly increasing and differentiable, by locally uniform convergence of the differentiated Gaussian series. For \(H(x,z)=(x^2+z)/(1+x)^2\) we have \(\partial_xH=2(x-z)/(1+x)^3>0\) when \(z<x\), and \(\partial_zH>0\). Consequently \({\cal E}\) is strictly increasing with strictly positive derivative, and its limits at zero and infinity are zero and one. Let \(s_*=s_\varepsilon\) and \(a_c=A_c(s_*)\). Define
\[
 g(x,z)=(1-\varepsilon^2)x^2-2\varepsilon^2 x+z,\qquad
 \beta=\partial_x g(a_1,a_2)=\frac{2(a_1-a_2)}{1+a_1}>0 .
\]
The reconstruction inequality implies \(g(S_{i,1},S_{i,2})\le\varepsilon^2=g(a_1,a_2)\). The exact quadratic expansion, averaged over rows, now gives
\begin{equation}\label{eq:binding-concentration}
 0\ge\beta(\overline S_1-a_1)+(\overline S_2-a_2)
    +(1-\varepsilon^2)\frac1n\sum_i(S_{i,1}-a_1)^2.
\end{equation}
For a sequence with \(n\ge s_*A/2\), Lemma~\ref{lem:gaussian-volume} bounds each difference \(\overline S_c-a_c\) from below by \(b_c(n/A-s_*)-O_c(r^{-1})\). The cases \(n<s_*A/2\) already satisfy the claimed upper bound. Positivity of \(\beta b_1+b_2\) yields \(n\le s_*A+O(r^{d-1})\).

\paragraph{Converse for the margin at capacity.}
Suppose \(n/A\to s_*\). Inequality~\eqref{eq:binding-concentration} and the lower bounds on its first two terms imply \(n^{-1}\sum_i(S_{i,1}-a_1)^2\to0\). In the expected margin against the value assigned to column \(j\ne i\), centering gives the exact factor \(n(P_{ii}-P_{ij})/(n-1)\). Indeed a distinct pair of uniformly sampled labels has expected inner product \(-1/(n-1)\). Thus for \(\gamma>0\), writing \(\gamma_n=\gamma(1-1/n)\),
\[
 M_{ij}\le 1-\gamma_n(1+S_{i,1}).
\]
In particular the right side is nonnegative on all rows. At every fixed integer \(c\ge2\), this gives \(S_{i,c}\le S_{i,1}[1-\gamma_n(1+S_{i,1})]^{c-1}\). Since \(S_{i,1}\) is uniformly bounded and converges in empirical mean square to \(a_1\), we can take limits in the averaged inequality. Together with Lemma~\ref{lem:gaussian-volume}, it gives
\[
 a_c\le a_1[1-\gamma(1+a_1)]^{c-1}.
\]
For \(q_*=\exp[-\ell_d^2/(2s_*^{2/d})]\) we have \(a_c\ge q_*^c\), by using a shortest lattice vector. Taking \(c\)-th roots and then \(c\to\infty\) forces \(q_*\le1-\gamma(1+a_1)\), or \(\gamma\le\Gamma(s_*)\). Thus a fixed larger margin rules out every sequence of feasible densities tending to \(s_*\). The reconstruction upper bound then gives the strict limsup inequality.

\paragraph{Lattice construction and width.}
Take the lattice of density \(s'\le s_*\) cut down to \(B_r\) and rescale to the unit ball. Use tied queries and the allowed positive column masses \(w_i=\exp(-\rho\|k_i\|^2/2)\) from \eqref{eq:prob}. They cancel the unequal key-norm terms exactly, so \(M_{ij}=\exp(-\rho\|k_i-k_j\|^2/2)\). Each off-address odds entry is in \([0,1]\), and each row's entries are a subset of the full lattice odds. Its probability margin \(P_{ii}-\max_{j\ne i}P_{ij}\) is at least \(\Gamma(s')\). Its orthogonal-code squared error is at most \({\cal E}(s')^2\). To see the last assertion, along any coordinate increase of a list \(t_j\in[0,1]\), with \(x=\sum t_j\) and \(z=\sum t_j^2\), the derivative of \(H(x,z)\) is \(2[x-z+t_j(1+x)]/(1+x)^3\ge0\). Add the omitted lattice entries and pass to the convergent limit.

A centered regular simplex of \(n\) unit values multiplies every squared reconstruction error for the orthogonal code by \(n/(n-1)\), and likewise multiplies each probability margin by \(n/(n-1)\). These identities use the simplex Gram matrix and the zero coefficient sum in each difference of two probability vectors, including a point mass. For \(s'=s_*-C/r>0\), smoothness and the strictly positive derivative of \({\cal E}\) at \(s_*\) give enough slack to absorb the simplex error factor, as \(n\asymp r^d\). The function \(\Gamma\) is positive and decreasing, so the margin is at least \(\Gamma(s_*)\). Lattice counting by fundamental cells gives \(n=s_*A+O(r^{d-1})\). The lattice cell diameters stay bounded for \(s'\) near \(s_*\).

For \(m/\log\rho\to\infty\), fix any \(s'<s_*\) first. Use groups of \(k=\lfloor\min(\sqrt m,\sqrt r)\rfloor\) values, each group a regular simplex independently rotated in \(\mathbb R^m\). Delete fewer than \(k\) lattice points to make the cardinality a multiple of \(k\). The sum of the values is zero, and within-group absolute inner products off the diagonal are \(1/(k-1)\). Across groups, spherical concentration and the union bound give absolute inner products at most \(C\sqrt{\log n/m}\) with positive probability, since each pair from distinct groups consists of independent uniform unit vectors. Let \(\eta=o(1)\) bound all these absolute inner products. For a reconstruction coefficient vector \(b\) the difference from the orthogonal squared error is at most \(\eta\|b\|_1^2\le4\eta\). A score margin differs from the corresponding probability margin by at most \(2\eta\), since the readout uses convex weights. These estimates hold for every assignment. Both constraints have strict slack at \(s'<s_*\), because \({\cal E}\) is strictly increasing and \(\Gamma\) strictly decreasing. Let \(s'\) increase to \(s_*\) after taking the limit in \(\rho\).